\documentclass[11pt,letterpaper]{amsart}
\usepackage[hmargin=1.18in,vmargin=1.12in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{enumitem}
\usepackage[hidelinks,pdfauthor={},pdftitle={The Geometry of Information under Addition}]{hyperref}
\numberwithin{equation}{section}
\setlist{itemsep=2pt,topsep=5pt,leftmargin=1.8em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem*{definition}{Definition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\ind}{\mathbf 1}

\newcommand{\eps}{\varepsilon}
\newcommand{\calF}{\mathcal F}
\newcommand{\calI}{\mathcal I}
\newcommand{\calL}{\mathcal L}
\newcommand{\calN}{\mathcal N}

\newcommand{\calA}{\mathcal A}
\newcommand{\calB}{\mathcal B}
\newcommand{\dd}{\,d}

\newcommand{\half}{\tfrac12}

\newcommand{\paperpart}[2]{%
  \clearpage
  \pdfbookmark[0]{Part #1. #2}{paperpart#1}%
  \begingroup\centering\large\bfseries Part #1.\quad #2\par\endgroup
  \nobreak\smallskip}
\begin{document}
\title[The geometry of information under addition]{The Geometry of Information under Addition}
\begin{abstract}
Source polarization on a compact metrizable abelian group gives a
nonnegative martingale of relative entropies. We determine the
Lebesgue decomposition of its measure on the space of branches.
The absolutely continuous density is the logarithm of the order of
a random finite quotient. The singular part has integer density, in
units of \(\tfrac12\log 2\), with respect to a universal random walk
measure. The same integer determines the frequency and size of
deviations from quotient laws. On the circle, for every fixed
\(\eps>0\) and finite initial deficit \(I_0\),
\[
 \Prob(I_n>\eps)=\frac{2I_0}{\log 2}\sqrt{\frac{2}{\pi n}}+o(n^{-1/2}).
\]
We obtain joint Brownian excursion limits and the first correction
in the critical polarization window. On connected groups with \(I_0>0\) the entropy
tree determines the leading nonconstant eigenvalue of posterior
resampling and its multiplicity. On tori, experiments with the
same tree can nevertheless have Le Cam distance tending to one.
Finally, we identify the absolutely continuous density, in bits,
with the optimal limiting entropy cost of reproducing the overlap
of the polarized shift experiment by matrix rank tests. The proof
gives a sharp bound for the cost of addition under rank perturbations
and Zariski degeneration.
\end{abstract}
\maketitle

{\small\leftskip=3pc\rightskip=3pc
\noindent\textbf{AI use:} This paper was written by GPT-6.3 Astra through interactive prompting by Roelof van Dijk. All mathematical novelty should be attributed to the LLM.\par}

\section{Introduction}

Let \(X_1,X_2\) be independent copies of a random variable \(X\) taking values in a finite abelian group \(G\). The elementary identity
\begin{equation}\label{eq:finitechain}
 H(X_1+X_2)+H(X_2\mid X_1+X_2)=2H(X)
\end{equation}
relates two questions about addition in \(G\). The first is to estimate the increase in entropy on forming the sum \(X_1+X_2\). The second is to estimate the information that this sum gives about one of the summands. Indeed, both quantities are equal to
\[
 g=H(X_1+X_2)-H(X)=\calI(X_2;X_1+X_2).
\]
For instance, \(g=0\) precisely when \(X\) is uniform on a coset of a subgroup of \(G\) \cite{Tao}. In this case the sum and the conditional law of \(X_2\) given the sum are again uniform on cosets of the same subgroup.

The iteration of \eqref{eq:finitechain}, retaining the conditioning variables at each stage, is the source polarization transform of Ar{\i}kan \cite{Source}. We study this iteration on compact abelian groups. In this setting it is convenient to replace \(H(X)\) by the relative entropy of the law of \(X\) with respect to Haar probability measure. On a finite group this is simply \(\log|G|-H(X)\). The resulting process is a nonnegative martingale, but it need no longer be uniformly integrable. For instance, on the circle its limit is almost surely zero, irrespective of its initial value \cite{SGKW}.

The mean of this martingale at every depth is its initial value
\(x\). On a finite group the limit accounts for the entire mean.
On the circle with \(x>0\), branches of probability of order \(n^{-1/2}\)
carry deficits of order \(\sqrt n\). Both behaviours occur in a
single source on \(\Z/2\times\T\). We describe them by two measures
on the same space of branches.

There is also a statistical distinction. The tree of entropies
need not determine the decisions available from the source.
It does, however, determine the limiting cost of reproducing the
overlap of two translates. We give a formula for this cost in
terms of the absolutely continuous part of the branch measure.

\subsection{Source polarization}
Throughout the paper \(G=(G,+)\) denotes a compact metrizable abelian group with Haar probability measure \(m_G\). We use natural logarithms except where a base is indicated. We measure the costs of matrix presentations in bits. We write \(H\) for discrete entropy, \(\calI\) for mutual information, \(D(P\Vert Q)\) for relative entropy and \(\TV(P,Q)=\sup_A|P(A)-Q(A)|\) for total variation distance.

\begin{definition}[Entropy deficit]
A source on \(G\) is a pair \((X,W)\), where \(X\) takes values in \(G\) and \(W\) takes values in a standard Borel space. We refer to \(W\) as the side information and to a value of \(W\) as a tag. Writing \(P_w=\calL(X\mid W=w)\), we define the \emph{entropy deficit} of the source by
\[
 I=I(X\mid W):=\E D(P_W\Vert m_G).
\]
We assume throughout that \(I<\infty\). Thus \(P_w\) is absolutely continuous with respect to \(m_G\) for almost every \(w\).
\end{definition}

Given two independent copies \((X_1,W_1),(X_2,W_2)\) of the source, we form the two sources
\[
 \begin{array}{ll}
 - &: (X_1+X_2,\ (W_1,W_2)),\\
 + &: (X_2,\ (W_1,W_2,X_1+X_2)),
 \end{array}
\]
called the minus and plus transforms, respectively. Since \((x_1,x_2)\mapsto(x_1+x_2,x_2)\) preserves product Haar measure, the chain rule gives \(I^-+I^+=2I\). More precisely, we have
\begin{equation}\label{eq:jump}
 I^-=I-g,\qquad I^+=I+g,\qquad
 g=\calI(X_2;X_1+X_2\mid W_1,W_2).
\end{equation}
We refer to \(g\) as the entropy increment, or jump. In particular \(0\le g\le I\).

For a finite word \(w\) in the signs \(-,+\), denote by \(I(w)\) the deficit obtained by applying the indicated transforms in order. Thus \(I(\varnothing)=x:=I(X\mid W)\) and
\[
 I(w-)+I(w+)=2I(w).
\]
Let \(\Omega=\{-,+\}^{\mathbb N}\) with the fair product measure \(\Prob\), and let \(\calF_n\) be the sigma field generated by the first \(n\) signs. If \(w_n\) is the prefix of length \(n\), then \(I_n:=I(w_n)\) is a nonnegative martingale. In particular, there is a unique finite measure \(Q\) on \(\Omega\) such that
\begin{equation}\label{eq:cylinder}
 Q([w])=2^{-|w|}I(w)
\end{equation}
for each cylinder \([w]\). The total mass of \(Q\) is \(x\).

\subsection{Approximation by quotient laws}

Let \(L\) be a finite subgroup of the dual group \(\widehat G\), and let \(K=L^\perp\). Then \(K\) is open and \(|G/K|=|L|\). Write \(Z=X+K\) for the image of \(X\) in \(G/K\).

\begin{definition}[Quotient error]
For a source \((X,W)\) define
\[
 A_L:=H(Z\mid W),\qquad D_L:=\E D(P_W\Vert P_W*m_K),
\]
where \(m_K\) is Haar probability measure on \(K\). We set
\[
 C_L:=A_L+D_L,\qquad C_*:=\inf_{L\le\widehat G,\ |L|<\infty} C_L.
\]
We append the argument \(n\) to denote the value of any of these quantities at the random word \(w_n\).
\end{definition}

The term \(A_L\) vanishes precisely when \(W\) determines the coset \(Z\), and \(D_L\) vanishes precisely when \(P_W\) is invariant under translation by \(K\) almost surely. Thus \(C_L=0\) if and only if \(P_W\) is almost surely Haar on a coset of \(K\), the coset being allowed to depend on \(W\). We call such a source a \emph{quotient law}. Disintegration over \(G/K\) gives
\begin{equation}\label{eq:cost}
 I=\log|L|-A_L+D_L.
\end{equation}
Thus \(\lvert I-\log|L|\rvert\le C_L\). Equality of \(I\) and \(\log|L|\) alone does not imply that \(C_L\) is small. For example, on \((\Z/2)^2\) take \(X\) uniform on the first coordinate axis and \(W\) constant. If \(G/K\) is the first coordinate, then \(I=\log|L|=\log 2\), but \(A_L=D_L=\log 2\).

\subsection{The boundary and the exceptional branches}

Identify the two signs with \(-1,+1\) and let \(S_n\) be their sum through time \(n\), with \(S_0=0\). For each integer \(k\ge1\) let \(T_k=\inf\{n\ge0:k+S_n=0\}\). The stopped martingale \((k+S_n)\ind_{\{T_k>n\}}\) defines a measure \(\mu_k\) by
\[
 \mu_k(A)=\E\big[\ind_A(k+S_n)\ind_{\{T_k>n\}}\big]
 \qquad(A\in\calF_n).
\]
The measures \(\mu_k\) increase to a \(\sigma\)-finite measure \(\mu\), singular with respect to \(\Prob\), for which \(S_n\to+\infty\) almost everywhere. We recall the construction in Section~\ref{sec:boundary}. Write
\[
 b:=\tfrac12\log 2,\qquad c:=\sqrt{2/\pi}.
\]

\begin{theorem}[Lebesgue decomposition and integrality]\label{th:main}
Let \((X,W)\) be a source on \(G\) of finite entropy deficit, and let \(Q\) be given by \eqref{eq:cylinder}. There exist a random finite subgroup \(\Lambda\le\widehat G\) on \((\Omega,\Prob)\) and a nonnegative integer-valued function \(r\in L^1(\mu)\) such that
\begin{equation}\label{eq:main}
 Q=(\log|\Lambda|)\,\Prob+b\,r\,\mu .
\end{equation}
More precisely,
\[
 C_\Lambda(n)\longrightarrow0\quad\Prob\text{-almost surely},
 \qquad \frac{I_n}{bS_n}\longrightarrow r\quad\mu\text{-almost everywhere}.
\]
For independent products of sources the functions \(r\) add \(\mu\)-almost everywhere. If \(G=\T^d\), where \(\T=\R/\Z\), then \(r\le d\) almost everywhere.
\end{theorem}

We call \(r\) the \emph{rank} of the source. Taking total masses in \eqref{eq:main} and using \eqref{eq:cost}, we obtain
\[
 x-\E\lim_{n\to\infty}I_n=x-\E\log|\Lambda|=b\int_\Omega r\,d\mu.
\]
For the deviation probability it is the measure of \(\{r>0\}\) that occurs.

\begin{theorem}[Asymptotic distribution of the quotient error]\label{th:count}
With the notation of Theorem~\ref{th:main}, for every fixed \(\eps>0\) we have
\begin{equation}\label{eq:count}
 \lim_{n\to\infty}\sqrt n\,\Prob\{C_*(n)>\eps\}
                         =c\,\mu\{r>0\}.
\end{equation}
The same limit holds with \(C_*(n)\) replaced by \(\sup_{j\ge n} C_*(j)\). For \(t>0\),
\[
 \lim_{n\to\infty}\sqrt n\,\Prob\{C_*(n)>t\sqrt n\}
    =c\sum_{j\ge1}\mu\{r=j\}\exp\left(-\frac{t^2}{2b^2 j^2}\right).
\]
\end{theorem}

For connected \(G\), the dual is torsion-free, so \(C_*=I\) and \(Q\) is singular. On the circle the dimension bound implies that \(r\) is an indicator. As \(Q(\Omega)=x\), Theorems~\ref{th:main} and~\ref{th:count} give
\begin{equation}\label{eq:circle}
 \lim_{n\to\infty}\sqrt n\,\Prob(I_n>\eps)
       =\sqrt{\frac2\pi}\,\frac{2x}{\log 2}\qquad(\eps>0).
\end{equation}
For a fixed finite group, \(I_n\le\log|G|\) and \(r=0\) almost everywhere. The resulting \(o(n^{-1/2})\) estimate is not uniform over finite cyclic groups, as shown in Section~\ref{sec:count}.

Theorem~\ref{th:paths} gives a path version of the last limit in
Theorem~\ref{th:count}. Several sources on the same sequence of signs
have a common limiting excursion, with amplitudes \(b r_i\).
For a circle source with \(x>0\), conditional on \(I_n>\eps\),
the rescaled path on \([0,1]\) converges to \(b\) times a Brownian
meander. For connected \(G\) and \(x>0\), the same coefficient \(c\mu(r>0)\) that occurs in
\eqref{eq:count} also governs the term of order \(n^{-1/4}\) at
the doubly exponential transition (Theorem~\ref{th:window}).

\subsection{The entropy tree and the shift experiment}

Given the source, let \(E_\theta\) be the law of \((W,\theta+X)\)
for \(\theta\in G\). The deficits \(I(w)\) at all words determine
\(Q\) and conversely. On a connected group with \(x>0\), even the words consisting
entirely of minus signs determine the largest nonconstant eigenvalue
of posterior resampling and its multiplicity (Theorem~\ref{th:ray}).
The full tree still permits the following separation.

For two experiments \(E,F\) with the same parameter space, write
\[
          \delta(E,F)=\inf_T\sup_\theta\TV(T E_\theta,F_\theta),
\]
where \(T\) ranges over Markov kernels independent of the parameter.
The Le Cam distance is the maximum of the two directed deficiencies.

\begin{theorem}[Separation in Le Cam distance]\label{th:opposite}
On each of the two sequences of groups \((\Z/2)^d\) and \(\T^d\), there are pairs \(E_{\rm independent},E_{\rm common}\) of tagged shift experiments with identical information at every word, the same terminal subgroup on almost every fair branch, and the same integer rank on almost every escaping branch, for which
\[
 \delta(E_{\rm independent},E_{\rm common})\longrightarrow1,\qquad
 \delta(E_{\rm common},E_{\rm independent})\longrightarrow0 .
\]
On the tori even the leading nonconstant eigenvalue and its multiplicity agree.
\end{theorem}

The proof in Section~\ref{sec:decisions} varies the dependence
between the coordinates of the side information while preserving
the law of each one-coordinate history.

\subsection{The cost of reproducing the overlap}

At the node \(w_n\) let \(O_n(z)\) be the common mass of the
two laws of the shift experiment at parameters \(0\) and \(z\),
that is, one minus their total variation distance. On almost every
fair branch \(O_n\) converges uniformly to \(\ind_{\Lambda^\perp}\).
Thus reproducing the overlap amounts in the limit to testing
whether a sum vanishes in a finite quotient. We use the matrix
rank tests of \cite[Section~2]{Tate}. At depth \(n\) the test
chooses a continuous finite quotient \(\pi_n\) of \(G\). Its response
\(R_n(z)\) is the mean normalized rank over independent uniform rows
of sums \(\epsilon_i\pi_n(z)\), with prescribed signs \(\epsilon_i\).
The test matrix is a fixed sum of tensor products reading one
matrix per cell. For each symbol the available matrices share a
block decomposition before perturbation and Zariski degeneration
(Sections~\ref{sec:exchange} and~\ref{sec:degenerate}).

Given a uniform symbol, draw a block type \(T\) in proportion to
dimension before these operations. If the dimension of that type
is \(d_T\), the presentation entropy in bits is
\[
                  \kappa=H_2(T)+2\E\log_2 d_T .
\]
This is the entropy of the type and two conditionally independent
uniform coordinates in its block. The cost is per symbol. The
auxiliary dimension and number of summands are unrestricted.
Under the hypotheses of
Theorem~\ref{th:degrank}, testing a quotient of order \(N\) costs
at least \((1-o(1))\log_2 N\) bits. Scalar quotient indicators
attain \(\log_2 N\). The type itself may be independent of the symbol.

Fix the number of rows and their signs and let the row length
tend to infinity. Write \(B_n=1+\log_2\dim M_n\) for the memory
parameter and \(\bar\eta_n\) for the mean relative codimension of
the common kernel of the perturbations. An approximation is admissible
if \(\log B_n=o(n)\) and
\[
        B_n^j\left(\bar\eta_n+\|R_n-O_n\|_{L^1(m_G)}\right)\to0
                  \qquad(j=0,1,\ldots).
\]
Thus polynomial memory dimension and errors decreasing as any
fixed inverse power of the depth suffice. The precise model is
given in Section~\ref{sec:operational}.

\begin{theorem}[Operational decomposition]\label{th:operational}
On almost every fair branch, the minimum of \(\liminf_n\kappa_n\)
over admissible approximations of \(O_n\) is
\[
                      \mathcal C=\log_2|\Lambda|=-\log_2\left(\lim_n\int_G O_n\,dm_G\right).
\]
A single rule using only the current prefix attains this limit
almost surely and in \(L^1(\Prob)\). In particular,
\begin{equation}\label{eq:operational}
 \frac{Q}{\log 2}=\mathcal C\,\Prob+\tfrac12 r\,\mu,\qquad
 \frac{I_0}{\log 2}=\E\mathcal C+\tfrac12\int_\Omega r\,d\mu .
\end{equation}
\end{theorem}

The lower bound holds even if the tests are chosen with knowledge
of the entire branch. It also holds for tests on \(G\) itself under
the measurability assumptions of Section~\ref{sec:operational}. The attaining rule uses a prediction
of the terminal subgroup. Section~\ref{sec:operational}
identifies the minimum expected cost on every measurable branch
event and recovers the singular measure from the residual deficits
on cylinders.

\begin{example}[Products of circle sources]
On \(\T^2\), let \(X\) be uniform on \([0,1/4)\times\T\) and \(X'\) uniform on \([0,1/2)^2\). Both deficits equal \(2\log 2\). The first rank is an indicator of a set of \(\mu\)-measure four. The second rank is twice an indicator of a set of measure two, since the two independent coordinates undergo the same sequence of transforms. The limits in \eqref{eq:count} are therefore \(4c\) and \(2c\), respectively.
\end{example}

\begin{example}[A measure with both components nonzero]\label{ex:mixed}
Let \(X=(U,V)\) on \(\Z/2\times\T\), with \(U\) a fair bit and \(V\) an independent uniform point on a semicircle. Take \(W=U\). At every node the first coordinate is determined by the side information and contributes \(\log 2\) to the deficit. If \(\calA\) is the set on which the second coordinate has rank one, then
\[
             Q=(\log 2)\Prob+b\,\ind_{\calA}\mu,\qquad \mu(\calA)=2.
\]
The two components have equal mass.
\end{example}

\subsection{Outline of the proofs}

\emph{The boundary.}
The inverse estimate in Theorem~\ref{th:inverse} associates a common subgroup to all conditional laws when \(g\) is small. A supermartingale estimate for \(\sqrt{A_L}+\sqrt{D_L}\) then gives a uniform bound on the probability of a subsequent deviation from this quotient.

For the singular component we first consider smooth sources on a product of a finite group and a torus. Under \(\mu_k/k\), the entropy of each successive coordinate, relative to Haar measure and conditional on the preceding coordinates, has a limiting ratio to the height \(k+S_n\). A Fisher information estimate bounds each limit above by \(b\). The entropy power inequality gives a lower bound on the increment of a concentrated circle law. Together with square summability of the increments of the normalized process, this excludes every limit in \((0,b)\). Approximation by finite-dimensional quotients then gives the decomposition for \(G\). A reflection estimate for the walk killed at zero yields Theorem~\ref{th:count}.

\emph{Statistical comparison.}
On the sum branch the squared Fourier coefficients multiply after
averaging over independent tags. A truncation of the convolution
justifies the entropy expansion even when the conditional densities
have no finite mean squared norm. We use this calculation in
Section~\ref{sec:spectrum} to determine which spectral data can
be read from the tree. Section~\ref{sec:decisions} compares the
experiment with its predicted quotient and proves
Theorem~\ref{th:opposite}.

\emph{The operational formula.}
We recover each of many independent labels by disjoint signed sums
with vanishing storage overhead. For exact block decompositions this
gives a direct decoding argument. For degenerations we use the
two products of \cite[Section~2]{Tate} to implement addition on
the group of labels. A staggered placement of the two registers
in the Euclidean tensor theorem \cite{Euclidean} gives the sharp cost
of addition. Averaging over the cosets of the limiting subgroup then
gives Theorem~\ref{th:operational}. Section~\ref{sec:tateapplication}
applies the rank bound to the Tate conjecture for divisors.

\subsection{Related work}
\paragraph{Polarization.}
Ar{\i}kan introduced channel and source polarization \cite{Arikan,Source} and studied more general butterfly transforms \cite{Butterfly}. For multilevel polarization see \cite{SP,NT} and, for countably many erasure levels, \cite{SIF}. On a fixed finite abelian group Nasser \cite[Theorem~1 and Lemmas~2, 4, 5]{Nasser} proved convergence to a quotient channel and characterized zero jump by posterior cosets. Theorem~\ref{th:prediction} controls all subsequent depths uniformly in the group.

On connected compact abelian groups, Sriramu, Gavalakis, Kontoyiannis and Wagner \cite[Theorem~1 and Remark~4]{SGKW} proved almost sure convergence to zero, observed the failure of uniform integrability and obtained the fixed-threshold bound \(O_\eps(n^{-1/12})\) using \cite{GKSW}. Here \(n=\log_2 N\) for block length \(N\). Theorem~\ref{th:count} gives the limit after multiplication by \(\sqrt n\), even for deviations at any subsequent depth. Theorem~\ref{th:window} treats thresholds \(\exp(-N^\beta)\), \(0<\beta<1/2\), and gives the first correction in the critical window.

\paragraph{Inverse entropy inequalities.}
Green, Manners and Tao \cite[Proposition~1.3]{GMT} approximate two discrete laws at small entropic Ruzsa distance by translates of a common uniform subgroup law. See also \cite[Theorem~2.1]{Blackthorn}. An online note \cite{AIT} records the sharp binary curve of Theorem~\ref{th:inverse} for an untagged law on a binary vector space, up to a factor of two in the distance convention. Here a single subgroup works for all tags on any compact metrizable abelian group.

The binary comparison uses Wyner and Ziv \cite{WZ}. Jog and Anantharam \cite{JA} determined the minimum sum entropy on abelian groups of order a power of two. Global convexity fails on the three-element group \cite{RR}. Lemma~\ref{lem:binary} requires small conditional entropy only in expectation.

\paragraph{Scales and ranks.}
For quantitative polarization via entropy growth see \cite{GV,BGNRS}. Yuan et al.\ \cite[Lemma~6.5]{Yuan} obtained an \(n^{-1/2}\) entrance-time bound for a discrete entropy process under a real transform. Our bound \eqref{eq:future} depends on the initial quotient error and is uniform in the alphabet. For related projection identities see \cite[Section~4]{Correia}.

Abbe \cite[Theorem~2]{Abbe} studies joint entropies of binary coordinates with the full past, and Haghighatshoar and Abbe \cite{HA} study R\'enyi information dimension under a real transform. Here the integer in Theorem~\ref{th:main} is the growth rate of \(I_n/b\) relative to \(S_n\) under \(\mu\). For exit measures see \cite{Follmer} and for the walk measure see \cite{NRY,Naj}.

\paragraph{Rank tests.}
The signed row model and recovery lines come from \cite[Section~2]{Tate}, building on the codes of Fazeli, Vardy and Yaakobi \cite{FVY}. Using the Euclidean tensor theorem \cite[Theorem~1.1]{Euclidean}, we obtain the leading constant one for addition and for signed tests in the regime of Theorem~\ref{th:degrank}. The cost depends on the distribution of block types sampled in proportion to dimension.
\paperpart{I}{The boundary of polarization}
\section{A local inverse theorem for the entropy increment}\label{sec:inverse}

If the conditional law \(P_W\) is Haar on a coset of a fixed open subgroup, then \(g=0\). We prove a quantitative converse in which the subgroup is common to the conditional laws and the error depends only on \(g\).

Let \(h(u)=-u\log u-(1-u)\log(1-u)\), with \(0\log0=0\). Define the increasing function \(\phi\) and its local inverse \(\psi\) by
\[
 \phi(h(u))=h(2u(1-u))-h(u),\qquad 0\le u\le1/50,\qquad
 \psi=\phi^{-1}.
\]
The value \(\phi(h(u))\) is the increment for a Bernoulli variable of parameter \(u\). We restrict \(\psi\) to \([0,1/288]\).

\begin{theorem}[Sharp local inverse]\label{th:inverse}
Suppose \(g\le1/288\). Put
\[
 d_z=\E\TV(P_W+z,P_W),\qquad K=\{z:d_z\le1/2\},\qquad L=K^\perp .
\]
Then \(K\) is an open subgroup and
\begin{equation}\label{eq:inverse}
                  C_L\le\psi(g)\le 2g,\qquad \psi(g)\sim g\quad(g\downarrow0).
\end{equation}
The first inequality is attained at every allowed value of \(g\) on the two-element group.
\end{theorem}

On a finite group with no tag, let \(U_K\) be independent and uniform on \(K\). Since \(H(X+U_K)=H(X\bmod K)+\log|K|\), the cost \(C_L\) is twice the entropic Ruzsa distance from \(X\) to \(U_K\). The small-doubling inverse theorem of Green, Manners and Tao \cite[Proposition~1.3]{GMT} gives a corresponding approximation for discrete laws. We obtain the sharp local dependence on \(g\) by estimating the mean total variation of translates of \(P_W\).

\subsection{A conditional binary comparison}

For \(a=h(u)\), \(b'=h(v)\), \(0\le u,v\le1/2\), write
\[
                         B(a,b')=h(u+v-2uv).
\]
On a finite group of order a power of two one can use the global entropy minimization theorem of Jog and Anantharam \cite{JA}. Here the quotient may have any order, and even a very small \emph{mean} entropy permits large individual entropies.

\begin{lemma}\label{lem:binary}
For independent pairs \((U,J),(V,J')\) with \(U,V\) in the same finite abelian group, suppose \(a_0=H(U\mid J)\) and \(b_0=H(V\mid J')\) are at most \(h(.02)\). Then
\[
                       H(U+V\mid J,J')\ge B(a_0,b_0).
\]
\end{lemma}

\begin{proof}
First suppose the tags are constant and \(a=H(U)\le h(.36)\), \(b'=H(V)\le h(.18)\). Translate the modes to zero. The probabilities \(p,q\) of missing zero are at most \(.36,.18\), respectively. Indeed entropy below \(\log 2\) forces a majority atom, and entropy dominates the entropy of its indicator. Set \(R=a-h(p)\) and \(T=b'-h(q)\).

The probability of a nonzero sum lies between \(p+q-2pq\) and \(p+q-pq\le .4752\). The indicator of a nonzero sum therefore supplies at least \(h(p+q-2pq)\). To bound the remaining entropy, also reveal which variables missed their modes. The events with precisely one miss give
\[
 H(U+V)\ge B(h(p),h(q))+(1-q)R+(1-p)T\ge B(a,b').
\]
For the last inequality, put \(\ell(u)=\log((1-u)/u)\). The partial derivative of \(B\) in the first argument is
\((1-2v)\ell(u+v-2uv)/\ell(u)\le1-2v\).
Increase the two arguments in succession.

For fixed second argument \(B\) is convex in the first, as in Mrs.\ Gerber's lemma \cite{WZ}. In the derivative formula the ratio is
\(\operatorname{arctanh}(ct)/\operatorname{arctanh}(t)\), with \(c=1-2v,\ t=1-2u\). It decreases in \(t\), since the coefficient ratios \(c^{2j+1}\) decrease. This last assertion follows by cross multiplication of the differentiated power series and pairing the terms with indices \(i,j\) and \(j,i\).

The following elementary estimate extends the supporting lines beyond the range of the binary comparison. A tangent in the first argument at any \(a_*\le h(.02)\) has value at most \(a\) for \(a\ge h(w)\), provided \(b'\le h(v_0)\), for either pair
\[
                   (v_0,w)=(.18,.36),\qquad (.02,.18).
\]
The verification is given in Appendix~\ref{app:tangents}.

Fix a second tag with entropy \(b'\le h(.18)\). For each first tag the output entropy dominates the tangent at \(a_0\), by the first part for \(a\le h(.36)\) and by \(H(U+V)\ge a\) for larger \(a\). Integrating gives at least \(B(a_0,b')\). For second tags above \(h(.18)\) use the bound \(b'\) itself. The second tangent extension, with the arguments reversed, now allows integration at \(b_0\). This proves the lemma, including zero means by continuity or determinism.
\end{proof}

\subsection{Selecting the subgroup}

Let \(V\) be an independent copy of \(W\) and set \(f_w(x)=\E_V\TV(x+P_V,P_w*P_V)\). Conditioning the sum on its first summand gives
\[
 g=\E D(X+P_V\Vert P_W*P_V).
\]
Here \(X+P_V\) denotes the translate of \(P_V\) by the realized value of \(X\). Pinsker's inequality and Jensen's inequality give \(\E f_W(X)^2\le g/2\). Translation invariance and the triangle inequality imply
\(d_z\le f_w(x)+f_w(x+z)\).
Square and integrate against the smaller of the two conditional densities at \(x\) and \(x+z\), then average. The integrated weight is \(1-d_z\), and the right-hand side is bounded by \(4\E f_W(X)^2\). Hence
\begin{equation}\label{eq:overlap}
                         (1-d_z)d_z^2\le 2g.
\end{equation}
It follows that \(d_z\le2\sqrt g\) on \(K\), while \(1-d_z\le8g\) off \(K\). Since \(4\sqrt g<1/2\), subadditivity and symmetry give a subgroup. Translation is continuous in Haar \(L^1\), so dominated convergence gives continuity of \(d_z\). Thus \(K\) is open and \(G/K\) finite.

Use \(A=A_L,D=D_L\) for this choice. Draw \(X,X'\) independently given the same tag. The preceding triangle argument gives \(\E d_{X-X'}^2\le2g\). If \(r_0\) is the mean probability of missing a modal coset, then
\[
 r_0\le\Prob(X-X'\notin K)\le\frac{2g}{(1-8g)^2}<.008.
\]
The first inequality follows because the collision probability of a distribution is at most its largest atom. Let \(E\) be the indicator that \(Z_2\) differs from its conditional mode given \(W_2\), with ties broken deterministically. On \(\{E=0\}\) the sum and \(W_2\) determine \(Z_1\). On \(\{E=1\}\) we bound the conditional entropy of \(Z_1\) by discarding the sum. Since \((Z_1,W_1)\) is independent of \((E,W_2)\), this gives
\[
 H(Z_1\mid Z_1+Z_2,W_1,W_2)\le h(r_0)+r_0 A.
\]
On the other hand, data processing and \eqref{eq:jump} give
\(\calI(Z_1;Z_1+Z_2\mid W_1,W_2)\le g\). Adding the inequalities yields
\[
 A\le\frac{g+h(r_0)}{1-r_0}<h(.02).
\]

\subsection{Contraction of the within-coset divergence}

For every open subgroup \(K\) with annihilator \(L\), we have
\begin{equation}\label{eq:contraction}
                         D_L^-\le\big(\sup_{z\in K}d_z\big)D_L.
\end{equation}
Reveal both individual cosets when forming the sum. This can only increase the conditional within-coset divergence. Translate each coset into \(K\). For a fixed first tag and coset, the channel adds the second noise and reports its tag and coset. Its rows at displacement \(z\in K\) have TV distance exactly \(d_z\), because the reported cells are disjoint and translation preserves them. Haar input gives Haar output conditional on the report.

For completeness, a channel of row diameter \(\rho\) contracts KL divergence by at most \(\rho\) \cite{PW}. For two input laws \(p,q\), pair equal masses from the positive and negative parts of \(p-tq\). After the channel, the smaller of their surviving masses is at most \(\rho\) times the original smaller mass by convexity of TV. The unpaired mass has just one sign. Integrate with \(dt/t\) over \(t>0\). This gives KL since the smaller mass is
\(\int(dp-t\,dq)_+-(1-t)_+\), and the hinge representation of \(x\log x-x+1\) has second derivative \(1/x\). Applying the estimate to the first conditional law and Haar, then averaging, gives \eqref{eq:contraction}.

\begin{proof}[Proof of Theorem~\ref{th:inverse}]
Subtract the chain rules \eqref{eq:cost} at the parent and the minus child. Lemma~\ref{lem:binary} and \eqref{eq:contraction} give
\[
             g=A^--A+D-D^-\ge\phi(A)+(1-2\sqrt g)D .
\]
The derivative of \(\phi\) at \(h(u)\) equals
\(2(1-2u)\log(\cosh\ell(u))/\ell(u)-1\).
It decreases from one and exceeds \(1/2\) on the stated interval, by convexity of \(\log\cosh\) and \(\log\cosh t\ge t-\log2\). Hence \(\phi\) is concave and \(\psi(g)\le2g\).

We next verify that \(1-2\sqrt g>g/\psi(g)\) for \(0<g\le1/288\). Set \(\psi(g)=h(u)\) and \(l=\log(1/g)\). Since \(h(u)\ge g\) and \(h(v)\le v(1+\log(1/v))\), we have \(u\ge g/(2l)\) using \(1+\log(2l)\le l\). For two independent Bernoulli variables of parameter \(u\), conditioning on their sum modulo two being one leaves entropy \(\log 2\) in the pair. Consequently
\[
 1-\frac{g}{h(u)}
 \ge\frac{2u(1-u)\log2}{h(u)}
 \ge\frac{1.96\log2}{1+l+\log(2l)}>2e^{-l/2}.
\]
The last comparison holds at \(l=\log288\) and the denominator times \(e^{-l/2}\) decreases thereafter. Since \(A\le\psi(g)\), concavity gives \(\phi(A)\ge Ag/\psi(g)\). This proves the bound, with the zero case immediate. A bit of bias \(\Prob(X=1)=u\) has \(K=\{0\}\), \(A=h(u)\) and \(D=0\), giving equality.
\end{proof}
\section{Uniform convergence to a quotient}\label{sec:prediction}

When the increment at a node is small, Theorem~\ref{th:inverse} gives a subgroup \(L\) for which \(C_L\) is small there. To control the error at the descendants of this node we estimate \(A_L\) and \(D_L\) separately. For example, on a connected group \(C_*=I\), so that the mean of \(C_*\) remains constant. A contraction estimate for \(C_*\) itself is therefore impossible. We shall instead obtain a local contraction estimate for \(\sqrt{A_L}+\sqrt{D_L}\).

\subsection{Conditional entropy identities}

Fix \(L\) at a node and put \(B_L=\log|L|-A_L\). Define
\[
 e_L=\calI(Z_2;X_1+X_2\mid Z_1+Z_2,W_1,W_2).
\]
In the plus transform, conditioning on \(X_1+X_2\) instead of \(Z_1+Z_2\) reduces the conditional entropy of \(Z_2\) by \(e_L\). The chain rule therefore gives
\begin{equation}\label{eq:balances}
 A_L^-+A_L^+=2A_L-e_L,\qquad
 D_L^-+D_L^+=2D_L-e_L.
\end{equation}
The second equality follows from the first and conservation of \(I\). In particular \(C_L\) is a supermartingale and
\begin{equation}\label{eq:gcost}
           g=A_L^--A_L+D_L-D_L^-\le C_L.
\end{equation}

For any finite dual subgroups \(L,M\), put
\[
 d(L,M)=\log\frac{|L||M|}{|L\cap M|^2}.
\]
This is a metric. The triangle inequality follows by multiplying \(L\cap M\) and \(M\cap N\) inside \(M\). In particular \(d(L,M)\ge\log2\) if \(L\ne M\). We have
\begin{equation}\label{eq:separation}
                         C_L+C_M\ge d(L,M).
\end{equation}
Indeed, the pair of quotient labels determines the label for \(L+M\) and each separately determines the label for \(L\cap M\). Conditional entropy submodularity gives \(B_L+B_M\le B_{L+M}+B_{L\cap M}\le I+\log|L\cap M|\). Now use \(C_L=\log|L|+I-2B_L\).

\subsection{A finite-depth estimate}

Define
\[
 V_L=\sqrt{A_L}+\sqrt{D_L},\qquad V=\min\{\tau,\inf_L V_L\}.
\]
We use the constants
\[
 \tau=1/24,\qquad a=\tau^2/4,\qquad
 \lambda=\frac{\sqrt{3/2}+\sqrt{1/2}}2<1.
\]
The family of finite subgroups of \(\widehat G\) is countable. Whenever \(V<\tau\) there is exactly one \(L\) with \(V_L<\tau\), by \eqref{eq:separation}. We call it the prediction at the current node.

\begin{theorem}[Uniform prediction]\label{th:prediction}
At depth \(m\ge1\) set
\[
 B_m(z)=\frac{\min(\tau,\sqrt z)}{(1-\lambda)m}
                      +\frac{8\tau z}{a\sqrt m}.
\]
Then \(\E V(m)\le B_m(x)\). Fix \(0<\kappa<-\log\lambda\). Except on an event of probability at most \(B_m(x)/\tau\), the prediction at depth \(m\) exists and satisfies
\[
                V_L(m+j)<\tau e^{-\kappa j}\quad\text{for all }j\ge0.
\]
In particular from depth \(n\) onward one can use the label predicted at \(\lfloor n/2\rfloor\), with \(C_L(k)<\tau^2 e^{-\kappa k}\) simultaneously for every \(k\ge n\), outside probability \(O((1+x)/\sqrt n)\).
\end{theorem}

\begin{proof}
Suppose \(V_L<\tau\). Suppress \(L\) for the next two displays. By Lemma~\ref{lem:binary}, \(A^-\ge A+\phi(A)\ge3A/2\). Translation within the subgroup fixes the Haar-averaged law, so two applications of Pinsker and the triangle inequality give \(d_z\le\sqrt{2D}\) there. Thus \eqref{eq:contraction} gives \(D^-\le\sqrt{2D}\,D\le D/2\). Using \eqref{eq:balances} and concavity of the square root, in both cases the largest possible average of the two square roots occurs at the least separated permitted pair. Hence
\begin{equation}\label{eq:local}
                       \half(V_L^-+V_L^+)\le\lambda V_L.
\end{equation}
When \(V=\tau\), both children have value at most \(V\) by definition. Thus \(V\) is a supermartingale and
\[
 (1-\lambda)\sum_{j<m}\E[V(j)\ind_{\{V(j)<\tau\}}]\le V(0)
                  \le\min(\tau,\sqrt x).
\]

We next bound the expected number of visits to \(\{V=\tau\}\) in terms of \(C_L(0)\) for an arbitrary fixed finite subgroup \(L\). When \(V=\tau\), \(g\ge a\) by Theorem~\ref{th:inverse}, since \(V_L^2\le2C_L\) for every \(L\). Of the two differences \(A_L^--A_L\) and \(D_L-D_L^-\), at least one is at least \(a/2\) by \eqref{eq:gcost}.

For \(M>0\) use the increasing concave function
\[
             f(t)=4Mt-t^2\quad(0\le t\le2M),\qquad
             f(t)=4M^2\quad(t>2M).
\]
For \(Y=A_L,D_L\) with \(Y\le M\), both children are at most \(2M\), so
\[
 f(Y)-\E[f(Y_{\rm next})\mid\calF_j]
   =(4M-2Y)(Y-\E[Y_{\rm next}\mid\calF_j])
                 +\E[(Y_{\rm next}-Y)^2\mid\calF_j].
\]
The first term is nonnegative. When \(V=\tau\) and both costs are at most \(M\), the two squared differences on the minus branch sum to at least \(g^2/2\) by \eqref{eq:gcost}. Thus the sum of the two expected drops is at least \(a^2/4\). Everywhere else the drops are nonnegative by concavity. Writing \(z=C_L(0)\), telescoping bounds the expected number of these visits by \(16Mz/a^2\). At most \(mz/M\) further visits in expectation have one cost above \(M\), by Markov's inequality. Choosing \(M=a\sqrt m/4\) bounds the total by \(8\sqrt m\,z/a\).

The mean of \(V(m)\) is at most the average of its first \(m\) means. Combine the two visit bounds and take the infimum over \(L\) to obtain
\begin{equation}\label{eq:restart}
       \E V(m)\le\frac{V(0)}{(1-\lambda)m}
                          +\frac{8\tau C_*(0)}{a\sqrt m}.
\end{equation}
The trivial label gives \(V(0)\le\sqrt x\) and \(C_*(0)\le x\).

Finally, condition on a prefix at depth \(m\) with \(V(m)<\tau\), and fix the corresponding \(L\). Stop \(e^{\kappa j}V_L(m+j)\) at its first crossing of \(\tau\). By \eqref{eq:local} the stopped process is a nonnegative supermartingale. The probability of a crossing is at most \(V(m)/\tau\). The same estimate holds trivially for the failure probability when \(V(m)=\tau\). Averaging proves the assertion.
\end{proof}

For each fixed \(\eps>0\), uniformly over all initial sources,
\begin{equation}\label{eq:future}
 \Prob\{\exists j\ge m:C_*(j)>\eps\}
       \le C_\eps\left(\frac{1}{m}+\frac{C_*(0)}{\sqrt m}\right).
\end{equation}
Indeed a crossing forces \(V(j)\ge\min(\tau,\sqrt\eps)\). The maximal inequality applied from depth \(m\), together with \eqref{eq:restart}, gives \eqref{eq:future}.

\subsection{Identification on fair branches}

The nonnegative martingale \(I_n\) converges almost surely. Therefore \(g_n=|I_{n+1}-I_n|\to0\). By Theorem~\ref{th:inverse}, eventually \(V(n)<\tau\) and \(V(n)\to0\). Once \(V(n)<\tau/\sqrt2\), both children retain the same label, since each component cost at most doubles. Thus the predictions stabilize almost surely to a finite subgroup \(\Lambda\) with \(C_\Lambda(n)\to0\). In particular \(I_n\to\log|\Lambda|\). The two errors also imply that the posterior approaches Haar on a modal coset in mean TV, by Pinsker within cosets and the bound \(1-\max p_i\le H(p)\) on the quotient.

For any fixed finite \(L\),
\begin{equation}\label{eq:Blim}
              B_L(n)\longrightarrow\log|L\cap\Lambda|
              \qquad\Prob\text{-almost surely}.
\end{equation}
Indeed, on a branch with terminal label \(M\), push the approximating coset law onto the quotient for \(L\). It is uniform on \(|L|/|L\cap M|\) points. Apply uniform continuity of entropy on that finite simplex. All these assertions hold simultaneously by countability.
\section{Quantization of the singular component}\label{sec:boundary}

Section~\ref{sec:prediction} identifies the almost sure limit of \(I_n\) under \(\Prob\). To determine the singular part of \(Q\), we study the normalized process \(I_n/(k+S_n)\) under the measures \(\mu_k\).

\subsection{The reference walk}

The measure we use is the positive-end measure for simple random walk, in the normalization below. See Najnudel, Roynette and Yor \cite[Ch.~4]{NRY} and Najnudel \cite[Proposition 2.1 and Section~5.1]{Naj}. We include the elementary construction.

Write \(y_n=k+S_n\), \(E_k=\{T_k=\infty\}\). The stopped height \(y_n\ind_{\{T_k>n\}}\) is a martingale. Under \(\mu_k/k\), the transition from height \(y\) to \(y\pm1\) has probability \((y\pm1)/(2y)\). Starting at \(z>a>0\), the probability of ever hitting \(a\) is \(a/z\), by summing the change of density at first hitting times and using fair recurrence. Each fixed height is therefore transient and \(y_n\to\infty\).

For \(l>k\), conditional survival above height \(l-k\) from \(l+S_n\) has probability \((k+S_n)/(l+S_n)\) on \(T_k>n\). Multiplying by the density shows \(\mu_l|_{E_k}=\mu_k\). Thus \(\mu=\lim_k\mu_k\) is supported on \(\bigcup_k E_k\), a fair null set, and \(\mu(E_k)=k\).

The following divergence will be used to exclude intermediate slopes in Lemma~\ref{lem:slope}.
\begin{equation}\label{eq:diverge}
                        \sum_{n\ge0}y_n^{-2}=\infty
                    \qquad\mu_k\text{-almost everywhere}.
\end{equation}
Indeed, the drift and conditional second moment of \(\log y_{n+1}-\log y_n\) are \(O(y_n^{-2})\) by the transition formula, including height one. On the event of a finite sum the total drift converges absolutely and the martingale part converges by stopping at bounded accumulated conditional variance. This contradicts escape to infinity.

\subsection{An asymptotic entropy inequality on the circle}

For a finitely supported random variable \(U\) in a torsion-free abelian group and an independent copy \(U'\), Tao \cite{Tao} proved that
\[
 H(U+U')\ge H(U)+\tfrac12\log 2-o(1)
 \qquad\text{as }H(U)\to\infty.
\]
Wang \cite{Wang} proves the asymptotic half-bit bound for independent summands of finite entropy in torsion-free abelian groups as the larger entropy tends to infinity. Liu \cite{Liu} treats successive convolution powers of a finitely supported law in such groups. On the circle the relevant regime is large relative entropy with respect to Haar measure. The following conditional estimate also quantifies the effect of unequal fibre entropies.

\begin{lemma}[Entropy increment at large deficit]\label{lem:half}
For a circle source with arbitrary side information and mean deficit \(x\), the jump satisfies \(\liminf_{x\to\infty}g\ge b\), uniformly over sources. More precisely, let \(A,B\) be independent copies of the deficit of a conditional law. Along any sequence with \(x\to\infty\) and bounded jumps,
\[
           g\ge b+\tfrac12\E\log\cosh(A-B)-o(1).
\]
In particular, \(g\to b\) in this regime forces \(\E|A-x|\to0\).
\end{lemma}

\begin{proof}
First take two possibly different circle densities \(f_1,f_2\) of deficits \(A,B\). The excess \(\gamma=(A+B)/2-D(f_1*f_2\Vert m_{\T})\) is at least \(|A-B|/2\), by convexity and translation invariance. Consider a sequence with \(A,B\to\infty\) and \(\gamma\) bounded.

Symmetric decreasing rearrangement can only decrease \(\gamma\). Indeed the compact Riesz--Sobolev inequality of Christ and Iliopoulou \cite{CI}, integrated over level sets, bounds the mass of the convolution on each set by that of the rearranged convolution on the centered arc of equal measure. This is majorization, so convexity of \(t\log t\) gives the claim.

After rearranging, each density is bounded by four off the arc \([-1/8,1/8]\) in \(\T=\R/\Z\). If the first tail has mass \(v\), splitting it from the core and using entropy concavity gives
\[
 h(f_1*f_2)\ge -(1-v)B+v\log(v/4),
\]
where \(h\) here denotes differential entropy for Haar probability. Since \(|A-B|\) and \(\gamma\) are bounded, \(v\to0\). The second tail mass also tends to zero. Let
\[
             F(s,t)=\tfrac12\log(e^{2s}+e^{2t}).
\]
Let \(J_i\) indicate membership of the \(i\)-th summand in the arc \([-1/8,1/8]\), and write \(s_i(j)\) for its differential entropy conditional on \(J_i=j\). If \(J_1=J_2=1\), the sum lies in \([-1/4,1/4]\), so the real entropy power inequality \cite{Stam} applies without reduction modulo one. On each of the remaining events the entropy of the sum is at least the larger of the two conditional entropies. Since \(F(s,t)\le\max(s,t)+b\), it follows that
\[
 \begin{aligned}
 h(f_1*f_2)
 &\ge \E F(s_1(J_1),s_2(J_2))-b\Prob(J_1J_2=0)\\
 &\ge F(-A-H(J_1),-B-H(J_2))-o(1).
 \end{aligned}
\]
In the second line we used the convexity of \(F\) and the identity
\(\E s_i(J_i)=h(f_i)-H(J_i)\). Both indicator entropies are \(o(1)\). As \(F\) is increasing in each variable and \(F(s-u,t-u)=F(s,t)-u\), we conclude that
\[
       \gamma\ge F(-A,-B)+(A+B)/2-o(1)
                  =b+\tfrac12\log\cosh(A-B)-o(1).
\]
This holds uniformly as \(\min(A,B)\to\infty\). Indeed any violating sequence must have bounded \(|A-B|\), because the proposed lower bound exceeds \(|A-B|/2\) by only \(\tfrac12\log(1+e^{-2|A-B|})\). The same inequality then bounds \(\gamma\) from above, reducing to the preceding case.

For independent conditional laws we have \(\E\gamma=g\) and
\(\E|A-x|\le\E|A-B|\le2g\). Thus, if \(x\to\infty\) and \(g\) remains bounded, both deficits tend to infinity in probability. The possible shortfall in the last display is bounded by \(b\) everywhere, so averaging proves the assertion. Finally \(\log\cosh\) is convex and increasing on the nonnegative axis. If \(g\to b\), Jensen gives \(\E|A-B|\to0\), hence \(\E|A-x|\to0\).
\end{proof}

\subsection{Conditional entropies along coordinate flags}

First suppose \(G=F\times\T^d\), where \(F\) is finite. Given the tag and the finite component, assume positive smooth torus densities with uniformly bounded log gradients. We do not require a lower bound on the probability of any finite label. At each node write \(U=(U_0,U_1,\ldots,U_d)\) for the variable, with \(U_0\in F\), and \(W\) for the full side history. Let \(B_j\) be the conditional Haar deficit of the prefix through coordinate \(j\), including \(U_0\). Put \(x_j=B_j-B_{j-1}\) for \(1\le j\le d\). Then
\begin{equation}\label{eq:prefix}
 B_j^-+B_j^+\ge 2B_j,\quad B_d=I,\qquad
 x_j^-\le x_j-g_j .
\end{equation}
Indeed, the sum of the prefixes is a function of the full sum. Conditioning the plus prefix on the latter can only increase its deficit, which proves the first inequality. For the last inequality, condition the \(j\)-th sum coordinate on both input prefixes through \(j-1\), in addition to the two copies of \(W\). This refines conditioning on the sum of the prefixes. The resulting deficit is \(x_j-g_j\), where \(g_j\) is the increment of \(U_j\) conditional on \(W,U_0,\ldots,U_{j-1}\), as in Lemma~\ref{lem:half}.

For the complementary upper bound, let \(J_j\) denote the mean Fisher information in the \(j\)-th coordinate of the full conditional density. If \(\xi_1,\xi_2\) are the corresponding input scores and \(\calF^-\) is generated by the sum and the two copies of \(W\), differentiation of the convolution in either factor gives
\[
 \xi^-=\E\left[\frac{\xi_1+\xi_2}{2}\,\middle|\,\calF^-\right].
\]
This is the score projection identity on the torus. For the Euclidean version see Madiman and Barron \cite[Lemma~1]{MB}. Given the sum \(s\) and the two conditional densities \(f_1,f_2\), the plus density at \(u\) is proportional to \(f_1(s-u)f_2(u)\). Hence \(\xi^+=\xi_2-\xi_1\). Independence and the zero means of the scores imply
\[
 J_j^-=\frac{J_j}{2}-
      \E\operatorname{Var}\left(\frac{\xi_1+\xi_2}{2}\,\middle|\,\calF^-\right),
 \qquad J_j^+=2J_j .
\]
In particular \(J_j(n)\le J_j(0)2^{S_n}\) at every node.
Marginalizing later coordinates can only reduce the mean squared score by Jensen, and conditioning on earlier ones divides by a factor independent of the current coordinate. For a circle density \(f\), \(\sup f\le1+\int|f'|\le1+\sqrt{J(f)}\). Taking logarithms and averaging yields the pathwise estimate
\begin{equation}\label{eq:score}
              x_j(n)\le\log(1+\sqrt{J_j(0)}\,2^{S_n/2}).
\end{equation}

\begin{lemma}[No intermediate slope]\label{lem:slope}
Under \(\mu_k\), every ratio \(x_j(n)/y_n\) converges almost surely to either zero or \(b\).
\end{lemma}

\begin{proof}
Throughout this proof expectations are taken under \(\mu_k/k\). The prefix ratios \(B_j(n)/y_n\) are bounded by \eqref{eq:score} and \(B_0\le\log|F|\). For \(y_n\ge2\) their drift is nonnegative, since
\[
 \E\left[\left.\frac{B_j(n+1)}{y_{n+1}}\right|\calF_n\right]
 =\sum_{\delta=\pm1}\frac{y_n+\delta}{2y_n}
                 \frac{B_j^\delta(n)}{y_n+\delta}
 =\frac{B_j^+(n)+B_j^-(n)}{2y_n}
 \ge \frac{B_j(n)}{y_n}
\]
by \eqref{eq:prefix}, where the superscripts \(+1,-1\) denote the two children. At height one the transition to zero has probability zero. The expected number of visits to one is finite, since each visit is followed by two with return probability \(1/2\).

For each bounded ratio \(R_n\) the negative drift thus has finite expected sum. Boundedness gives the same for the positive drift by telescoping. Subtracting the predictable drift gives an \(L^1\)-bounded martingale, so the ratios converge. Moreover
\[
 \E[(R_{n+1}-R_n)^2\mid\calF_n]=
 \E[R_{n+1}^2-R_n^2\mid\calF_n]-2R_n\E[R_{n+1}-R_n\mid\calF_n]
\]
has summable expectations under the changed probability. The same convergence and summability hold for differences \(z_n=x_j(n)/y_n\). Since the probability of a minus step is at least \(1/4\) for \(y_n\ge2\),
\[
             \sum_{n:y_n\ge2}\left(z_n-\frac{x_j^-(n)}{y_n-1}\right)^2
                  <\infty\quad\text{almost surely}.
\]
The limit of \(z_n\) lies in \([0,b]\) by \eqref{eq:score}. If it lies strictly inside, choose \(a'\) strictly between that limit and \(b\). Then \(x_j(n)\to\infty\), so eventually \(g_j\ge a'\). Consequently
\[
 z_n-\frac{x_j^-(n)}{y_n-1}
            \ge \frac{a'-z_n}{y_n-1}.
\]
The squares on the right have divergent sum by \eqref{eq:diverge}. This is the required contradiction.
\end{proof}

\subsection{Proof of Theorem~\ref{th:main}}

For these smooth sources let \(r\) be the number of nonzero limiting slopes. For every fixed cylinder \(C\), bounded convergence gives
\begin{equation}\label{eq:recover}
 b\int_C r\dd\mu_k
 =\lim_n\int_C\frac{I_n}{y_n}\dd\mu_k
 =\lim_n Q(C\cap\{T_k>n\})=Q(C\cap E_k).
\end{equation}
This identifies the restriction to \(E=\bigcup_k E_k\). To account for its complement let \(B_0(n)\) be the finite-component deficit. It is a bounded submartingale. At a first hit of zero from height \(k\), \eqref{eq:score} gives
\[
  I_{T_k}-B_0(T_k)\le\sum_j \log(1+\sqrt{J_j(0)}\,2^{-k/2}).
\]
Under \(\Prob\), \(T_k<\infty\) almost surely and \(T_k\to\infty\). For \(k\) beyond the length of \(C\), summing first-hit cylinders gives \(Q(C\cap E_k^c)=\E[\ind_C I_{T_k}]\). The right side tends to \(\E[\ind_C\log|\Lambda|]\), since every finite dual subgroup lies in \(\widehat F\) and \eqref{eq:Blim} applies to that prefix. This proves \eqref{eq:main} for smooth sources.

\paragraph{Approximation on an arbitrary compact group.}
Exhaust the countable dual by increasing finitely generated subgroups. The duals of these subgroups are quotients \(F_i\times\T^{d_i}\) by Pontryagin duality and the structure theorem for finitely generated abelian groups. Project to such a quotient, keep \(W\), then add an independent positive smooth approximate identity in the torus coordinates. The initial deficits \(x_i\) can be chosen to tend to \(x\) from below. Indeed the projected densities are conditional expectations under \(m_G\) times the tag law, and the characters generate the Borel sigma field. Martingale convergence and lower semicontinuity of relative entropy give convergence of the deficits. The same conclusion for smoothing follows by \(L^1\) approximation and convexity. For each fixed smoothing kernel the required score bounds are uniform over all tags and occupied finite labels.

Writing \(I_i(w)\) for the deficit after approximation, we have for every word \(w\)
\begin{equation}\label{eq:domination}
                           I_i(w)\le I(w).
\end{equation}
At a finite depth the transform is an invertible additive transformation of a block of independent inputs, with earlier outputs revealed in succession. This follows by induction from the two-child rule. Give the observer the original preceding outputs and all added noises. These determine the noisy preceding outputs. The current noisy output is now a known translate of the projection of the current original output. Conditioning and data processing give \eqref{eq:domination}.

Thus \(Q_i\le Q\) and the mass of the difference is \(x-x_i\to0\). In particular \(Q\ll\Prob+\mu\). On \(E\), the densities divided by \(b\) converge in \(L^1(\mu)\), so their limit \(r\) is integer-valued by subsequence extraction. On \(E^c\), the density is the fair limit of the cylinder ratios \(I_n\), by the martingale differentiation theorem for finite measures. Equivalently, the absolutely continuous part differentiates by conditional expectation, and the limit of the singular part is zero since Fatou on each cylinder gives an absolutely continuous measure dominated by that singular part.

Under \(\mu_k/k\), \(I_n/y_n\) is a nonnegative supermartingale, with only the omitted child at height one causing a possible loss. For each smooth approximation, \(I_i(n)/y_n\to br_i\) in \(L^1(\mu_k)\), and at every depth the integral of the difference of the ratios is at most \(x-x_i\) by \eqref{eq:domination}. Thus the almost sure limit is \(br\), also in \(L^1(\mu_k)\). Since \(y_n/S_n\to1\), this proves the ratio assertion. On a torus, smoothing in place gives \(r\le d\). Products add at every word by independence, proving Theorem~\ref{th:main}.

\subsection{Decomposition of the initial quotient error}

Put \(\sigma=b\int r\dd\mu\). Telescoping \eqref{eq:balances}, using the bounded convergence in \eqref{eq:Blim} and conservation of \(\E I_n\), yields the identity
\begin{equation}\label{eq:ledger}
 C_L(0)=\sigma+\E d(L,\Lambda)+
                         \sum_{n\ge0}\E e_L(n).
\end{equation}
Indeed, \(C_L(n)=\log|L|+I_n-2B_L(n)\), so \(\lim_n\E C_L(n)=\sigma+\E d(L,\Lambda)\) by \eqref{eq:main}. The difference \(\E C_L(n)-\E C_L(n+1)\) equals \(\E e_L(n)\) by \eqref{eq:balances}.

\begin{cor}[Sharp prediction from one jump]\label{cor:jump}
For every source,
\[
 g\le \sigma+\inf_{t\in\R}\E\big|\log|\Lambda|-t\big|.
\]
If \(g\le1/288\) and \(L\) is selected by Theorem~\ref{th:inverse}, then
\[
 \Prob(\Lambda\ne L)\le\frac{\psi(g)-\sigma}{\log2},
 \qquad \sum_{n\ge0}\E e_L(n)\le\psi(g)-g .
\]
The prediction bound is sharp at every allowed \(g\) when \(\sigma=0\).
\end{cor}
\begin{proof}
Subtract \(t/2\) from the masses of the two first cylinders in \eqref{eq:main} and sum absolute values. The result is at least \(g\) by \eqref{eq:jump} and at most \(\sigma+\E|\log|\Lambda|-t|\). Take \(t=\log|L|\), use \(d(L,\Lambda)\ge|\log|L|-\log|\Lambda||\), and apply \eqref{eq:ledger}. For a bit with error \(u\), the terminal log order is zero or \(\log2\), with mean \(\log2-h(u)\). The prediction is the full dual, so it fails with probability \(h(u)/\log2\).
\end{proof}

\subsection{Rational directions on a torus}

Let \(G=\T^d\). For each rational subspace \(V\le\Q^d\), choose a basis of \(V\cap\Z^d\) as the rows of a quotient map \(\pi_V:\T^d\to\T^{\dim V}\). Denote by \(B_V(n)\) the deficit of \(\pi_V X\) at depth \(n\), conditional on the full side information at that node. This quantity is independent of the chosen basis since two such bases differ by a unimodular matrix. The following pathwise rank inequality is related to entropy submodularity on lattices \cite{Harremoes}.

\begin{prop}\label{prop:flags}
On a common set of full \(\mu\)-measure,
\(R(V)=\lim B_V(n)/(bS_n)\) exists for all rational \(V\), is integer-valued, and satisfies
\[
 0\le R(V)-R(U)\le\dim V-\dim U\quad(U\subseteq V),\qquad
 R(V)+R(U)\le R(V+U)+R(V\cap U).
\]
In particular \(\dim V-R(V)\) is a monotone submodular integer rank.
\end{prop}
\begin{proof}
If \(U\subseteq V\), then \((V\cap\Z^d)/(U\cap\Z^d)\) is torsion-free and finitely generated, hence free. The same holds for \(\Z^d/(V\cap\Z^d)\). Thus a basis of \(U\cap\Z^d\) extends first to \(V\cap\Z^d\) and then to a unimodular basis of \(\Z^d\). In these coordinates Lemma~\ref{lem:slope} proves the assertion about increments for smooth sources. There are countably many flags. For general torus sources use smoothing in place with summable initial errors. At each node
\(0\le B_V-B_{V,i}\le I-I_i\).
The first comparison follows by revealing noises and the past as in \eqref{eq:domination}. For the second apply the same comparison to the complementary coordinates conditioned also on the current projected coordinates. The nonnegative integer differences \(r-r_i\) have summable integrals. Almost every path therefore has equal ranks for all sufficiently late approximations. The comparison transfers all the limits.

Finally extend a basis of the intersection lattice separately to the two lattices. Conditional mutual information of the extra coordinate lists given the intersection coordinates and the history is nonnegative. The joint map is a finite covering after projection to \(V+U\), so its deficit is at most \(B_{V+U}\). This gives the asserted inequality before division, and hence in the limit.
\end{proof}
\section{The distribution of exceptional branches}\label{sec:count}

To prove Theorem~\ref{th:count} we pass from \(\mu_k\) to \(\Prob\) using the reciprocal height of the walk. On a disconnected group this change of measure must be combined with a bound on the contribution of the finite quotients to \(I_n\).

\subsection{A local limit estimate for the killed walk}

For fixed \(k\), every measurable set \(A\subseteq\Omega\) and \(u\ge0\),
\begin{equation}\label{eq:killed}
 \lim_{n\to\infty}\int_A\frac{\sqrt n}{y_n}
                       \ind_{\{y_n>u\sqrt n\}}\dd\mu_k
                     =c e^{-u^2/2}\mu_k(A).
\end{equation}
To verify this first fix a cylinder. From its final height \(z>0\), the fair kernel killed at zero after \(m\) more steps is
\[
           p_m(j-z)-p_m(j+z),\qquad j\ge1,
\]
by reflection, where \(p_m\) is the fair walk mass function started at zero. Sum above the threshold. Only a window of width \(2z\) remains, containing \(z\) admissible parity sites. Stirling's formula gives \eqref{eq:killed} since \(m=n-O(1)\). The weights \(\sqrt n/y_n\) are uniformly integrable under \(\mu_k\). Indeed their integral on \(y_n\le\delta\sqrt n\) tends to \(ck(1-e^{-\delta^2/2})\) by subtraction. Approximation by finite cylinder unions proves the formula even for sets depending on the entire future.

\subsection{The contribution of finite quotients}

Write \(Y=\log|\Lambda|\). Each \(B_L(n)\) is a bounded submartingale with terminal value \(\log|L\cap\Lambda|\). Thus for all finite \(L\) simultaneously
\[
 B_L(n)\le\E[Y\mid\calF_n],\qquad
 0\le I_n-C_*(n)=\sup_L(2B_L(n)-\log|L|)
                      \le\E[Y\mid\calF_n].
\]
The right inequality uses \(B_L\le\log|L|\). The difference converges almost surely to \(Y\) by the fair-branch theorem. Uniform integrability then gives
\begin{equation}\label{eq:residual}
 \E C_*(n)\longrightarrow \sigma,\qquad
        C_*(n)/y_n\longrightarrow br\quad\text{in }L^1(\mu_k).
\end{equation}
For the second assertion the integral of the difference from \(I_n/y_n\) is at most \(\E[Y\ind_{\{T_k>n\}}]\to0\). The bound is uniform over the finite subgroups in the definition of \(C_*\).

\begin{proof}[Proof of Theorem~\ref{th:count}]
For the lower bound we use the inclusion
\[
 \{T_k>n,\ C_*(n)/y_n>b/2,\ y_n>2\eps/b\}\subseteq\{C_*(n)>\eps\}.
\] By \eqref{eq:residual} the indicator of \(C_*(n)/y_n>b/2\) converges in \(\mu_k\)-probability to \(\ind_{\{r>0\}}\). Uniform integrability and \eqref{eq:killed} give the lower coefficient \(c\mu_k(r>0)\).

For the upper bound we consider the event \(\{\sup_{j\ge n} C_*(j)>\eps\}\). At \(m=\lfloor(1-\delta)n\rfloor\), for \(0<\delta<1\), retain the prefixes
\[
                 H_m=\{T_k>m,\ C_*(m)/y_m>b/2\}.
\]
By the same calculation, \(\sqrt n\,\Prob(H_m)\) tends to \(c\mu_k(r>0)/\sqrt{1-\delta}\). On the discarded prefixes we have
\[
 \E[\ind_{H_m^c} C_*(m)]\longrightarrow
                   \sigma-b\int r\dd\mu_k.
\]
Indeed the total mean tends to \(\sigma\), and the retained contribution is the integral of the ratio over \(H_m\) under \(\mu_k\). Restart \eqref{eq:future} on each discarded prefix. Its total contribution after multiplication by \(\sqrt n\) has upper limit at most
\[
              \frac{C_\eps}{\sqrt\delta}
                         \left(\sigma-b\int r\dd\mu_k\right).
\]
First let \(k\to\infty\), then \(\delta\downarrow0\). This proves both fixed-threshold assertions.

For the threshold \(t\sqrt n\), Markov's inequality applied to \(C_*(n)\ind_{\{T_k\le n\}}\) and \eqref{eq:residual} give
\[
 \limsup_n\sqrt n\,\Prob\{C_*(n)>t\sqrt n,\ T_k\le n\}
 \le \frac{\sigma-b\int r\dd\mu_k}{t}.
\]
On \(T_k>n\), bracket \(C_*(n)/y_n\) within \(\eta\) of \(bj\) on each set \(\{r=j\}\). The error vanishes by uniform integrability. For \(j>0\) use \eqref{eq:killed} at \(t/(bj\pm\eta)\), and for \(j=0\) use the upper bound at \(t/\eta\). Truncation to finitely many \(j\) is legitimate by uniform integrability and finiteness of \(\mu_k\). Let \(\eta\downarrow0\), then remove the truncation and send \(k\to\infty\).
\end{proof}

\subsection{Sharp uniform order on finite cyclic groups}

Fix the circle density \(1+\tfrac12\cos(2\pi t)\), a member of the family in \cite[Section~V]{SGKW}. By \eqref{eq:circle} a positive constant times \(n^{-1/2}\) of the words at depth \(n\) have \(I_n>1\), asymptotically. Each such word has \(g_n>1/288\) by Theorem~\ref{th:inverse} since the only finite dual subgroup is trivial.

For a fixed \(n\) sample this density on a sufficiently fine cyclic grid, normalizing relative to uniform counting probability. The deficits at every word through depth \(n+1\) converge to their circle values. Indeed the full block density is a product of the original densities composed with inverse integral shears. Marginalization is integration over unused coordinates, replaced on the grid by Riemann sums. Uniform continuity gives uniform convergence of the marginals, and strict positivity bounds denominators away from zero at this fixed depth. Conditional entropies follow by integration.

Choose the grid separately for each \(n\) so that all the indicated words retain \(g_n>1/576\), with bounded starting deficits. Then \(C_*(n)\ge g_n>\tau^2\) by \eqref{eq:gcost}. Thus the order of the exceptional probability in Theorem~\ref{th:prediction} cannot be improved uniformly even over finite cyclic groups. The required grid size depends on \(n\).

\subsection{Intersections of exceptional sets}
For a circle source define its active set by \(\calA=\{r=1\}\). For two independent circle sources with active sets \(\calA,\calB\), their product has coefficient \(c\mu(\calA\cup\calB)\). Thus the overlap of their exceptional branches is recoverable from the three observed coefficients. More generally the coefficients of all subproducts give the measures of all unions of the active sets, and hence, by inclusion and exclusion, all intersections. The initial deficits alone give only the individual measures.

For binary channels, overlap of good indices is central to the compound capacity problem \cite[Theorem 5 and Example 6]{HKU}. A comparison at a finite prefix already detects nonalignment \cite[Theorem 3.4]{RSH}. On the circle the ordinary fair probability of every active set is zero. We compare these sets using \(\mu\).

\begin{prop}[Common activity and incomparability]\label{prop:overlap}
Every finite collection of circle sources of positive finite deficit has active sets with intersection of positive \(\mu\)-measure. On the other hand, there is a continuum of circle sources of the same deficit whose active sets are pairwise incomparable up to null sets.
\end{prop}

\begin{proof}
For each source choose a nonzero integer \(q\) such that
\[
       a=\E\big|\E(e^{2\pi i qX}\mid W)\big|>0 .
\]
This is possible by Fourier uniqueness. Multiply \(X\) by \(q\) on the circle and translate by a function of \(W\) so that its conditional first Fourier coefficient is real and nonnegative. At zero coefficient choose translation zero. Forget \(W\). The resulting first coefficient is \(a\).

Take a common \(t>0\) smaller than all these \(a\)'s. Add independent noise with density \(1+(t/a)\cos(2\pi u)\) to the transformed variable. All harmonics except the constant and the first pair disappear. The result has density \(f_t(u)=1+t\cos(2\pi u)\) for every source.

The new deficit is dominated at each word by the original deficit. Indeed reveal the old tags, the original past and the added noises at that word. The new past is then known and the current variable is a known translate of the original current variable multiplied by \(q\). This map preserves Haar, so the argument of \eqref{eq:domination} applies. Domination of cylinder masses implies domination of measures. Since circle ranks are indicators, the intersection contains the active set of \(f_t\) up to null sets, of measure \(D(f_t\Vert m_{\T})/b>0\).

For the second assertion fix \(0<t<1\). Report a tag \(J\in\{1,2\}\) with \(\Prob(J=1)=p\), and conditionally draw a circle point with density
\(1+t\cos(2\pi J u)\). Both conditional deficits equal \(x=D(f_t\Vert m_{\T})\), independently of \(p\). If two tags differ, their conditional densities convolve to Haar. If they agree, the resulting cosine amplitude is \(t^2/2\). Thus
\[
 I^-(p)=\big(p^2+(1-p)^2\big)D(f_{t^2/2}\Vert m_{\T}).
\]
This varies strictly on \(1/2<p<1\). By \eqref{eq:main} the active sets have the same total measure \(x/b\), but their intersections with the first minus cylinder have distinct measures \(I^-(p)/(2b)\). None can contain another up to null sets.
\end{proof}

There is an exact way to measure this difference using only finite trees. For circle sources \(U,V\) with active sets \(\calA,\calB\), respectively,
\[
 b\,\mu(\calA\mathbin{\triangle}\calB)
     =\lim_{n\to\infty}2^{-n}\sum_{|w|=n}|I_U(w)-I_V(w)|.
\]
Indeed the right side is the increasing limit of the variation masses of \(Q_U-Q_V\) on the finite prefix partitions. These generate the path sigma field, so the limit is the full variation mass, by approximating the positive set of the signed measure by finite unions of cylinders. In particular the first split already proves a lower bound of \(|I_U^--I_V^-|\) when the starting deficits agree.
\section{Joint excursion limits and the critical window}\label{sec:paths}

Theorem~\ref{th:count} counts large deficits at one time. Two refinements describe their evolution. At scale \(\sqrt n\) all sources on the same branch follow one excursion, with amplitudes prescribed by their ranks. At a doubly exponential threshold, the time spent at large deficit gives a correction to the Gaussian limit.

\subsection{Joint convergence to Brownian excursion measure}

Consider finitely many sources, possibly on different groups, evaluated along the same sequence of signs. Their rescaled deficits converge, in the sense of measures away from the zero path, to a mixture of scalar multiples of a common Brownian excursion. The mixing measure is determined by the joint distribution of the ranks under \(\mu\).

Let \(\calN\) be positive Brownian excursion measure normalized by
\(\calN(\sup e>u)=1/u\), with excursions continued by zero after their lifetime. Equivalently, start Brownian motion at \(z>0\), kill it at zero, multiply its law by \(1/z\) and let \(z\downarrow0\) away from the zero path. This is twice the normalization in \cite[Section~2]{LG}. Reflection gives the entrance law
\[
        \calN(e(t)\in du)=c\,u\,t^{-3/2}e^{-u^2/(2t)}\,du,\qquad u>0 .
\]

\begin{theorem}[Common excursion]\label{th:paths}
Let \(r_1,\ldots,r_d\) be the ranks of \(d\) sources evaluated on the same path. For each \(i\) let \(Y_i\) be either \(I_i\) or \(C_{*,i}\), extended to nonintegral times by linear interpolation. For fixed \(T>0\) let \(F\) be a bounded Lipschitz function on \(C([0,T],\R^d)\) which vanishes on a uniform neighborhood of zero. Then
\[
 \lim_{n\to\infty}\sqrt n\,\E F\left(
            \left(\frac{Y_i(nt)}{\sqrt n}\right)_{i,t}\right)
   =\int_\Omega\calN\left[F\big((b\,r_i(\omega)e(t))_{i,t}\big)\right]\dd\mu(\omega).
\]
\end{theorem}

\begin{proof}
We first record the walk limit. For a fair nearest-neighbor walk starting at a fixed positive integer \(z\), killed at zero, rescale time by \(n\), height by \(\sqrt n\) and mass by \(\sqrt n\). Its law on the stated test functions tends to \(z\calN\). We verify the normalization below. For related conditioned invariance principles see \cite{CC}.

Suppose the test vanishes below height \(\eta>0\). Stop on reaching zero or \(a_n=\lceil a\sqrt n\rceil\), where \(0<a<\eta\). The probability of reaching \(a_n\) is \(z/a_n\), and conditional on success the expected rescaled duration of the climb is at most \(a_n^2/n\), by the mean exit time \(z(a_n-z)\). Continue independently from \(a_n\). For fixed \(a\), the continuation converges to killed Brownian motion from \(a\) by Donsker's theorem and almost sure continuity of stopping at zero, since Brownian motion immediately crosses the level.

To estimate the error from omitting the initial segment, observe that only continuations reaching \(\eta\) can contribute. Their probability is at most \(a_n/(\eta\sqrt n)\), independently of the climb. By Markov's inequality, initial segments of rescaled duration greater than \(a\) therefore contribute \(O(za/\eta)\) in scaled mass in the limit. For shorter durations the uniform change is at most \(2a+o(1)\) plus the modulus of continuity of the continuation over intervals of length \(a\). After the walk limit the probability that this modulus exceeds \(a^{1/4}\) is at most \(C_T(1+1/a)\exp(-c_0/\sqrt a)\), by reflection on a grid, also for the stopped path. This probability is \(o(a)\). On the remaining paths the Lipschitz error tends to zero since the mass reaching \(\eta\) is bounded. The identical argument for Brownian motion from a starting point tending to zero gives the stated entrance-law limit.

For a finite branch measure \(R\) write \(D_j(R)=2^j R([w_j])\) at the current prefix. For two measures the maximal inequality applied to the absolute difference gives
\begin{equation}\label{eq:max}
 \sqrt n\,\Prob\left\{\max_{j\le nT+1}|D_j(R)-D_j(R')|>
                        \delta\sqrt n\right\}
             \le |R-R'|(\Omega)/\delta .
\end{equation}
An absolutely continuous finite measure has negligible rescaled path away from zero. Approximate its density in \(L^1(\Prob)\) by a bounded one and apply \eqref{eq:max}. The same holds for \(I-C_*\), which is bounded above by the conditional expectations of the integrable variable \(Y\) in Section~\ref{sec:count}.

For each singular density \(br_i\) first restrict to \(E_k\), then approximate in \(L^1(\mu_k)\) by a nonnegative function \(a_i\) of a fixed prefix of length \(l\). Use common \(k,l\) for all coordinates. At every depth \(j\ge l\) the resulting vector of cylinder ratios is exactly
\[
                    (a_i(w_l))_i\,(k+S_j)\ind_{\{T_k>j\}} .
\]
Earlier levels are bounded and disappear under scaling. Condition on \(w_l\) and apply the killed walk limit. The resulting weight \(2^{-l}(k+S_l)\ind_{\{T_k>l\}}\) equals \(\mu_k([w_l])\). This proves the formula for the approximating measures.

Finally \eqref{eq:max} controls errors larger than \(\delta\) in the rescaled paths. For smaller errors the Lipschitz bound costs \(O_F(\delta)\) times the scaled mass reaching a fixed positive height, uniformly bounded by \eqref{eq:max} with \(R'=0\). On the limiting side the same bounds follow from \(\calN(\sup e>u)=1/u\). Send the approximation error to zero and then \(\delta\) to zero.
\end{proof}

\paragraph{Conditional convergence to the Brownian meander.}
Assume \(x>0\) on the circle. Condition on \(I_n>\eps\) for fixed \(\eps>0\). On \([0,1]\) the rescaled trajectory converges to \(b\) times a standard Brownian meander, that is, a Brownian excursion under \(\calN\) conditioned to live past time one and restricted to that interval. Indeed first condition on \(I_n>\eta\sqrt n\). The entrance law has no atom at \(\eta>0\), so Theorem~\ref{th:paths} applies by continuous cutoffs. The scaled mass of \(\{\eps<I_n\le\eta\sqrt n\}\) tends to zero as \(\eta\downarrow0\) by Theorem~\ref{th:count}. For several sources, the limiting measure in Theorem~\ref{th:paths} is a sum over nonzero rank vectors. In each summand the path is proportional to the corresponding vector at all times.
\subsection{Doubly exponential thresholds}\label{sec:window}

For the remainder of this section assume \(G\) connected and \(x>0\). Then \(C_*=I\). Put \(A=c\mu(r>0)\), and let \(\Phi,\varphi\) be the standard normal distribution function and density. By Theorem~\ref{th:count}, for each fixed \(\eps>0\) the probability of \(I_n>\eps\) is asymptotic to \(A/\sqrt n\). The same constant occurs in the expansion at a doubly exponential threshold.

\begin{theorem}[Doubly exponential thresholds]\label{th:window}
For \(0<\beta<1/2\),
\[
 \sqrt n\,\Prob\{I_n\ge \exp(-2^{\beta n})\}
                     \longrightarrow A/\sqrt{1-2\beta}.
\]
Uniformly for \(z\) in each fixed compact interval,
\[
 \Prob\{I_n\ge\exp(-2^{(n+z\sqrt n)/2})\}
   =\Phi(z)+A n^{-1/4}\int_0^\infty\varphi(z+v)v^{-1/2}\,dv
                               +o(n^{-1/4}).
\]
\end{theorem}

The Gaussian term arises from the binomial distribution of the number of minus steps, as in the discrete refinement of Tanaka and Mori \cite{TM}. The correction of order \(n^{-1/4}\) is due to the probability of a delay of order \(\sqrt n\) before the quadratic bound for \(I^-\) becomes effective.

\subsubsection{Bounds for the deficit under convolution}

We first show that \(I^-\le C I^2\) for an absolute \(C\) under the sole assumption \(I<\infty\). For two densities with deficits \(a,d\), convolution contracts either deficit. If \(\max(a,d)\ge1\), then \(\min(a,d)\le ad\), so assume \(a,d\le1\). Clip the first density \(f\) at \(L=e^2\). Write \(t=\int(f-L)_+\), \(f_0=\min(f,L)/(1-t)\). For \(\Psi(v)=v\log v-v+1\), integration of \(\Psi'\) gives \(t\le a/2\) and \(\int\Psi(\min(f,L))\le a-2t\). Hence \(D(f_0)\le(a-2t)/(1-t)\le a\), using \(-(1-t)\log(1-t)\le t\). Use \(s,g_0\) for the corresponding quantities for the second density \(g\). Expanding the mixtures and using convexity gives
\[
 D(f*g)\le D(f_0*g_0)+td+sa .
\]
To see this, write \(f=(1-t)f_0+t f_1\) and \(g=(1-s)g_0+s g_1\), omitting components of zero weight. Convexity of relative entropy and its contraction under convolution give
\[
 \begin{aligned}
 D(f*g)&\le (1-t)D(f_0*g)+tD(g)\\
       &\le (1-t)(1-s)D(f_0*g_0)+(1-t)sD(f_0)+td .
 \end{aligned}
\]
The clipped densities are bounded by \(2L\), and \(\Psi(v)\ge(v-1)^2/(2\max(1,v))\). Thus \(\|f_0-1\|_2^2\le4La\), and similarly for \(g_0\). Apply Cauchy--Schwarz to \((f_0-1)*(g_0-1)\) and use \(D(u)\le\|u-1\|_2^2\). This gives \(D(f*g)\le(16e^4+1)ad\). Average over the independent tags.

Second, for each nontrivial character, its energy
\[
                 s_\chi=\E|\E(\chi(X)\mid W)|^2
\]
squares on a minus step and cannot decrease on a plus step. The first statement follows by independence, the second by conditioning. Pinsker gives \(I\ge s_\chi/2\). Some initial energy is positive by Fourier uniqueness and countability.

For a fixed smooth torus approximation from Section~\ref{sec:boundary}, whenever \(I_i(j)\ge1\) at depth \(j\), a nontrivial energy there is at least \(\exp(-C_i(j+1))\). Indeed the score formulas bound each log gradient in supremum norm by \(C_i2^j\). Integrating on a ball of radius comparable to \(2^{-j}\) around a maximum gives \(\|f\|_\infty\le C'_i2^{dj}\) for each conditional density in dimension \(d\). Consequently \(\int|\nabla f|^2\le C''_i2^{(d+2)j}\). By Parseval the frequencies outside a ball of radius \(C'''_i2^{(d+2)j/2}\) contribute at most \(1/2\) to \(\int|f-1|^2\) for large enough \(C'''_i\). The mean total is at least one, and at most exponentially many frequencies remain.

\subsubsection{A delay with a square-root tail}

Let \(M_j\) count minus steps. Define
\[
 H_j=\max(1,-\log I_j),\qquad U_j=2M_j-2\log_2 H_j .
\]
The initial positive energy implies \(-C_0\le U_j\le2M_j\). Write \(L_j=-\log(CI_j)\) with the quadratic constant above. Since \(I^+\le2I\), iteration gives for every \(j\ge m\)
\begin{equation}\label{eq:delay}
 L_j\ge2^{M_j-M_m}(L_m-(\log2)R_m),\qquad
 R_m=\sum_{l>m}2^{-(M_l-M_m)}.
\end{equation}
The \(R_m\) have a common exponential tail. Group terms by the number of minus choices. The successive plus runs \(G_k\) have \(\Prob(G_k\ge l)=2^{-l}\) and \(R_m\le\sum_{k\ge0}2^{-k}(1+G_k)\). Apply Jensen with weights \(2^{-k-1}\) to a small positive exponential.

We need the slowly shrinking cutoff
\begin{equation}\label{eq:slow}
                   \sqrt m\,\Prob(I_m\ge e^{-m^{1/4}})\longrightarrow A.
\end{equation}
The lower bound follows from a fixed cutoff. For the upper bound repeat the retained-prefix split in Section~\ref{sec:count} at time \(\lfloor(1-\delta)m\rfloor\). On discarded prefixes apply Theorem~\ref{th:prediction} to the remaining steps, predicting at their midpoint. Its error is at most a constant times \(1/(\delta m)+I_{\rm prefix}/\sqrt{\delta m}\), and on success the final deficit is exponentially small in \(\delta m\). The discarded mean tends to \(\sigma-b\int r\dd\mu_k\), giving the same upper limit after \(k\to\infty\) and \(\delta\downarrow0\).

Exclude \(I_m\ge e^{-m^{1/4}}\) and \(R_m>m^{1/4}/(4\log2)\). The excluded probability is \((A+o(1))/\sqrt m\). Otherwise \eqref{eq:delay} gives \(H_j\ge2^{M_j-M_m}H_m/2\) for every \(j\ge m\) and sufficiently large \(m\). Hence
\begin{equation}\label{eq:delayupper}
                        U_j\le U_m+2\quad(j\ge m).
\end{equation}
For a lower prediction use the prefix variable
\[
 U_m^{(i)}=\max\big(\{-C_0\}\cup
 \{2M_l-2\log_2(C_i(l+1)):0\le l\le m,\ I_i(l)\ge1\}\big).
\]
Increasing \(C_i\) if necessary, the energy bound and \(I_i(j)\le I_j\) give \(U_j\ge U_m^{(i)}\) for every \(j\ge m\), without an exceptional event.

As \(t\to\infty\) with \(m/t\to\infty\), we have
\begin{equation}\label{eq:delaytail}
 \limsup\sqrt t\,\Prob(U_m\ge t)\le A,\qquad
 \liminf\sqrt t\,\Prob(U_m^{(i)}\ge t)\ge A_i:=c\mu(r_i>0).
\end{equation}
For the upper bound apply \eqref{eq:delayupper} starting at \(l=\lfloor(1-\delta)t\rfloor\). Outside its exceptional set we need \(2M_l\ge t-2\), exponentially unlikely. For the lower bound take \(l=\lceil(1+\delta)t\rceil\). The event \(I_i(l)\ge1\) has probability \((A_i+o(1))/\sqrt l\), and failure of the required binomial inequality has exponentially small probability. Send \(\delta\downarrow0\). Taking \(l=\lfloor t/2\rfloor\) in the upper argument, or using \(U_m\le2m\) when \(m<l\), also gives \(\Prob(U_m\ge t)\le C_1/\sqrt t\) for all \(m,t\ge1\). Finally \(A_i\to A\) by integrality and \(L^1(\mu)\) convergence of the ranks.

\subsubsection{Asymptotic expansion in the critical window}

\begin{proof}[Proof of Theorem~\ref{th:window}]
For the first assertion take \(m=\lfloor(1-2\beta-\delta)n\rfloor\), with \(\delta>0\) small. Outside the exceptional set in \eqref{eq:delayupper}, the target event requires \(2(M_n-M_m)\le2\beta n+2\), exponentially unlikely. For the lower bound take \(m=\lfloor(1-2\beta+\delta)n\rfloor\). Whenever \(I_i(m)\ge1\), the lower prediction ensures success unless \(M_n-M_m>\beta n-\log_2(C_i(m+1))\), also exponentially unlikely. Send \(i\to\infty\) and then \(\delta\downarrow0\).

For the second assertion the event is exactly
\[
                          2M_n-n\le z\sqrt n+U_n
\]
for large \(n\). Take \(m=\lfloor n^{2/3}\rfloor\). Replace \(U_n\) from above by \(U_m+2\) and from below by \(U_m^{(i)}\). The upper error \(O(m^{-1/2})\) is \(o(n^{-1/4})\). Replacing either bound by its positive part costs \(O(n^{-1/2})\) by the bounded negative part and the independent suffix's maximum atom.

Write \(V\) for either nonnegative replacement, \(Y=2M_m-m\), \(l=n-m\). Subtract the unshifted probability \(\Phi(z)+O(n^{-1/2})\). Conditional on the prefix, Berry--Esseen on the independent suffix gives the difference up to \(O(l^{-1/2})\) as
\[
 \E\int_0^{V/\sqrt n}\sqrt{n/l}\,
     \varphi\left(\sqrt{n/l}(z+v-Y/\sqrt n)\right)\,dv .
\]
Both \(V\) and \(Y\) are measurable with respect to the prefix. The event \(|Y|>\sqrt m\log n\) contributes less than any inverse power, since the integral is bounded by one. On its complement the integrand converges uniformly on compact \(z,v\) sets to \(\varphi(z+v)\). For bounded \(z\) it is dominated by \(C_2 e^{-v^2/8}\). After multiplication by \(n^{1/4}\), the expected integrand including \(\ind_{\{V\ge v\sqrt n\}}\) is bounded by \(C_3v^{-1/2}e^{-v^2/8}\) by the uniform tail estimate. Use \eqref{eq:delaytail} for each \(v>0\) and integrate the resulting upper and lower bounds. Let \(i\to\infty\). The same proof along every convergent sequence \(z_n\to z\) gives compact uniformity.
\end{proof}
\paperpart{II}{What the entropy tree determines}
\section{Convolution powers and the spectrum of posterior resampling}\label{sec:spectrum}

The measure \(Q\) and the tree of deficits determine one another by \eqref{eq:cylinder}. We now ask what they determine about the source as a statistical experiment. For a nontrivial group the all-minus branch already recovers the leading nonconstant eigenvalue of a natural operator. For connected groups and positive deficit it also recovers the multiplicity.

\subsection{The sum branch on a connected group}

The word \(-^j\) corresponds to the sum of \(2^j\) independent copies of \(X\) conditional on the corresponding copies of \(W\). We relate the masses of these nested cylinders to the spectrum of the posterior resampling operator.

Assume in this subsection that \(G\) is connected and \(x>0\). Let \(f_w\) be the conditional Haar density and write
\[
 s_\chi=\E|\widehat f_W(\chi)|^2,\qquad
 \rho=\max_{\chi\ne1}s_\chi,\qquad
 L_0=\{\chi\ne1:s_\chi=\rho\},\qquad k=|L_0|.
\]
Let \(\Theta\) be independent of \((X,W)\) with law \(m_G\), and set \(Y=(W,\Theta+X)\). Define \(T:L^2(m_G)\to L^2(\calL(Y))\) by \(Th=\E[h(\Theta)\mid Y]\). The sum \(\Theta+X\) is Haar and independent of \((X,W)\). Let \(X'\) have conditional law \(P_W\), independently of \((\Theta,X)\) given \(W\). Posterior resampling therefore gives
\[
 (T^*Th)(\theta)=\E h(\theta+X-X'),\qquad T^*T\chi=s_\chi\chi .
\]
In particular, the second moment in the definition of \(s_\chi\) is taken after conditioning. For example, a uniform random translation of a fixed density gives a uniform marginal, but observing the translation leaves all \(s_\chi\) unchanged.

\begin{theorem}[Convolution powers on connected groups]\label{th:ray}
Let \(J_m\) be the mean conditional deficit of \(X_1+\cdots+X_m\) given all \(m\) tags, for independent copies of one source. Then \(0<\rho<1\), \(k\) is finite and even, and for some \(0<\eta<\rho\),
\begin{equation}\label{eq:ray}
                     J_m=\frac{k}{2}\rho^m+O(\eta^m).
\end{equation}
In particular, writing \([-^j]\) for the cylinder of \(j\) initial minus signs, put
\[
                   u_j=2^jb\int_{[-^j]}r\dd\mu.
\]
Then \(\lim u_j^{1/2^j}=\rho\) and \(\lim u_j^2/u_{j+1}=k/2\).
\end{theorem}

For a circle source with active set \(\calA\), the integral in the definition of \(u_j\) is \(\mu(\calA\cap[-^j])\). The second limit counts the conjugate pairs of leading characters.

\begin{proof}
Riemann--Lebesgue on each fibre and dominated convergence give \(s_\chi\to0\) off finite sets. Some \(s_\chi>0\) by uniqueness and countability. Each nonconstant character has Haar image the full circle. Absolute continuity therefore gives \(|\widehat f_W(\chi)|<1\) almost surely. This proves the assertions about \(\rho,k\), including pairing by complex conjugation.

The hypothesis \(x<\infty\) need not imply \(\E\|f_W\|_2^2<\infty\). We therefore truncate the convolution before applying Parseval's identity. Choose a cutoff \(M\) so large that, on writing
\[
       f_w=g_w+h_w,\qquad h_w=f_w\ind_{\{f_w>M\}},\qquad
       q_w=\int h_w,\qquad \delta=\E q_W,
\]
we have \(\delta<\rho\). For a fixed list of tags write \(F=f_1*\cdots*f_m\), \(H=h_1*\cdots*h_m\) and \(v=\prod_i q_i\). Replace the term in which every draw lies in its tail by uniform mass, setting
\[
                  U=F-H+v .
\]
Then \(U\) is a density bounded by \(mM+1\), by sorting the terms of \(F-H\) according to the first bounded draw. The expected entropy cost is exponentially small. Indeed, applying the binary mixture identity to both densities gives
\[
 \E|D(F)-D(U)|
 \le \delta^{m-1}\E[q_W D(h_W/q_W)]+h(\delta^m).
\]
Here \(D\) is divergence from Haar, \(h\) is binary entropy, and zero-weight terms are omitted. For the tail convolution use contraction against the first normalized tail and independence of the other weights. The expectation is finite since
\(q_w D(h_w/q_w)=\int h_w\log h_w-q_w\log q_w\).
If \(\delta=0\) the replacement is unnecessary.

Let \(\rho'<\rho\) bound the remaining nonconstant energies and choose \(\max(\rho',\delta)<s<\rho\). Write \(P\) for the Fourier projection off the constant and \(L_0\). The term of \(F-H\) whose first bounded draw is at position \(i\) is
\[
             h_1*\cdots*h_{i-1}*g_i*f_{i+1}*\cdots*f_m .
\]
Its expected squared \(L^2\) norm after \(P\) is at most \(M\delta^{i-1}s^{m-i}\). Indeed each earlier factor contributes at most \(\E q_W^2\le\delta\), each later one contributes at most \(s\) at each retained frequency, and Parseval gives \(\int g_i^2\le M\). By the triangle inequality in the joint space of tags and position,
\[
               \E\|PU\|_2^2\le
               M s^{m-1}\left(\sum_{i=1}^m(\delta/s)^{(i-1)/2}\right)^2
               =O(s^m).
\]
For \(\chi\in L_0\), \(|\widehat U(\chi)-\widehat F(\chi)|\le v\), while \(\E|\widehat F(\chi)|^2=\rho^m\). Hence
\(\E\|U-1\|_2^2=k\rho^m+O(s^m)\).

It remains to justify the quadratic approximation to entropy. For the leading modes
\[
       \max_{\chi\in L_0}\E|\widehat f_W(\chi)|^3<\rho
\]
by strict inequality on nonzero coefficients. Independence, finiteness of \(L_0\) and \(\E v=\delta^m\) bound the expected integral of the cubed absolute leading sum by \(O(s_1^m)\) for some \(s_1<\rho\). The remaining part \(PU\) has supremum at most \(mM+k+2\), so its expected cubed integral is \(O(ms^m)\). Now use
\[
       |t\log t-(t-1)-(t-1)^2/2|\le C|t-1|^3\qquad(t\ge0),
\]
which follows by Taylor expansion at one and continuity of the ratio elsewhere. Absorb polynomial factors by increasing the error base strictly below \(\rho\). This proves \eqref{eq:ray}. Finally \(u_j=I(-^j)=J_{2^j}\) by Theorem~\ref{th:main} and the definition of the minus child. The two limits follow.
\end{proof}

Appendix~\ref{app:spectral} gives the sharp upper bound for \(\rho\)
at fixed \(x\) and a dimension-independent bound for \(k\).

\subsection{Leading characters on disconnected groups}\label{sec:erasures}

For a bit, let the tag select point mass at zero with probability \(p\in(0,1)\) and the uniform law otherwise. The nonconstant energy is \(p\), but \(J_m=(\log2)p^m\). The sum is uniform as soon as one uniform draw occurs. The expected third power of the coefficient now equals its second moment. This is precisely where the quadratic approximation in the proof ceases to give the leading constant.

Let \(G\) be an arbitrary compact metrizable abelian group. Continue to use the notation \(s_\chi,\rho,L_0,J_m\) of Section~\ref{sec:spectrum}. First assume \(0<\rho<1\). Call a leading character \(\chi\in L_0\) an \emph{erasure character} if \(|\widehat f_W(\chi)|\in\{0,1\}\) almost surely. Its revealing event
\[
                       A_\chi=\{|\widehat f_W(\chi)|=1\}
\]
has probability \(\rho\). On that event \(\chi(X)\) is determined by the tag. Group the erasure characters by equality of these events up to null sets. Adjoin the trivial character to each class to form \(H_1,\ldots,H_l\). Write \(k_0\) for the number of other leading characters.

\begin{theorem}[The leading coefficient on a general compact group]\label{th:erasure}
Suppose \(0<\rho<1\). Then each \(H_i\) is a finite subgroup of the dual. For some \(0<\eta<\rho\),
\[
 J_m=\rho^m\left(\frac{k_0}{2}+
                         \sum_{i=1}^{l}\log|H_i|\right)+O(\eta^m).
\]
Thus a leading character whose coefficient can have intermediate modulus contributes \(1/2\). An entire class of characters revealed together contributes the logarithm of its subgroup order.
\end{theorem}

\begin{proof}
Complex conjugation preserves the revealing event, so each class contains the inverse of each of its characters. Two characters determined on the same event have their quotient determined there. If their quotient is nontrivial, its energy is at least \(\rho\). By maximality its coefficient must vanish almost surely outside that event. This proves the subgroup assertion. Finiteness follows from \(s_\chi\to0\) off finite sets.

Use the same truncation \(F,H,v,U\) as in Theorem~\ref{th:ray}. All bounds through the expected squared norm of the remaining modes are unchanged. In particular for some \(s<\rho\),
\[
 \E\|PU\|_2^2=O(s^m),\qquad \E|D(F)-D(U)|=O(s^m),
\]
increasing \(s\) if necessary. Let \(B_i\) be the event that all \(m\) tags lie in the revealing event for class \(i\). Then \(\Prob(B_i)=\rho^m\). For distinct classes the intersection of their revealing events has probability strictly less than \(\rho\), so pairwise overlaps of the \(B_i\)'s have exponentially smaller probability.

On \(B_i\), the sum lies in a single coset of \(H_i^\perp\). Hence \(D(F)\ge\log|H_i|\). For the reverse estimate use \(D(U)\le\log\int U^2\). The constant and the nontrivial characters of \(H_i\) together contribute at most \(|H_i|\) to this integral. For every other leading character \(\xi\), writing \(A_i\) for the revealing event of the class,
\[
 \E[\ind_{B_i}|\widehat F(\xi)|^2]
              =\left(\E[\ind_{A_i}|\widehat f_W(\xi)|^2]\right)^m .
\]
The base is strictly less than \(\rho\), since equality would place \(\xi\) in the same class. Replacing \(F\) by \(U\) costs at most \(2\E v=2\delta^m\) per coefficient. Parseval and \(\log(1+t)\le t\) now give
\[
 \E[\ind_{B_i}D(F)]=\rho^m\log|H_i|+O(s_1^m)
\]
for some \(s_1<\rho\). Double counting intersections costs exponentially less than \(\rho^m\), since \(D(U)\le\log(mM+1)\) and the expected truncation error is exponentially small.

Outside the union of the \(B_i\)'s all erasure coefficients of \(F\) vanish. The other \(k_0\) leading modes retain their full expected squared mass up to exponentially smaller errors by the preceding restricted moment calculation. Their third moments have bases strictly less than \(\rho\). The same quadratic expansion as in Theorem~\ref{th:ray}, restricted to this complement, therefore gives \(k_0\rho^m/2+O(s_2^m)\) with \(s_2<\rho\). Adding the contributions proves the formula.
\end{proof}

\paragraph{Reduction to the case of spectral radius less than one.}
If \(\rho=1\), let \(H\) consist of all characters of energy one, including the trivial one. This is a finite subgroup by the same reasoning. Given the tag, \(X\) lies on one coset of \(K=H^\perp\). Translate it into \(K\) by a representative of that coset and retain the tag. For every \(m\), the original \(J_m\) equals \(\log|H|\) plus the mean deficit for the translated sum on \(K\). Indeed, given the tags, the total translation is known. Every character of \(K\) extends to \(G\), so no nontrivial character of the translated source has energy one. Apply Theorem~\ref{th:erasure} there unless all nonconstant energies vanish, in which case every conditional law is Haar on \(K\) and the remainder is zero. This last assertion also covers an initially uniform source.

\paragraph{Identification from cylinder masses.}
In the general case use \(2^j Q([-^j])=J_{2^j}\), including both terms of \eqref{eq:main}. Its limit gives the always known quotient's log order. Subtract this limit and call the remainder \(v_j\). Unless \(v_j\) vanishes identically, the limits of \(v_j^{1/2^j}\) and \(v_j^2/v_{j+1}\) give the residual rate and the coefficient in Theorem~\ref{th:erasure}. The coefficient even determines \(k_0\) and \(\prod_i|H_i|\) separately. Two decompositions would make a nonzero half-integer the logarithm of a positive rational number, contradicting the irrationality of every nonzero integral power of \(e\) after squaring. The argument uses the limiting coefficient exactly.

\begin{example}[Nonuniqueness of the leading multiplicity]\label{ex:indistinguishable}
Let \(G=\Z/2\times\Z/3\), and choose \(0<p<1\). Each coordinate has a reported flag. When its flag is on the coordinate is zero, and otherwise it is uniform. Given the flags the coordinates are independent. Compare a single common flag of probability \(p\) with two independent flags each of probability \(p\).

At every node, conditional on the tags, each coordinate is either known or uniform, and the two coordinates remain conditionally independent. A sum coordinate is known if both input coordinates are known. With the sum given, the second coordinate is known if at least one is known. Thus the marginal probability \(p_w\) of being known starts at \(p\) and evolves by
\[
                p_{w-}=p_w^2,\qquad p_{w+}=2p_w-p_w^2 .
\]
The recursions depend only on the marginal flag probabilities. In both experiments \(I(w)=p_w\log 6\) for every word. Even the terminal subgroup agrees almost surely under the same branch choices, since the two marginal probabilities have the same limit in \(\{0,1\}\).

With the common flag all five nonconstant characters have energy \(p\). With independent flags the three characters supported on just one factor have energy \(p\), while the other two have energy \(p^2\). The leading multiplicities are five and three. The entropy coefficient is \(\log 6\) in both cases, once from a subgroup of order six and once from two subgroups of orders two and three. Thus on disconnected groups the cylinder masses need not determine the leading multiplicity.

On \((\Z/2)^d\) the same construction gives multiplicities \(2^d-1\) and \(d\), still with identical information at every node. We use this pair to prove Theorem~\ref{th:opposite} in Section~\ref{sec:decisions}.
\end{example}
\section{Statistical comparison and separation}\label{sec:decisions}

The sum branch gives spectral data about the shift experiment. We first give a positive comparison with a deterministic quotient when the increment is small. We then prove that two experiments with the same entire tree can have Le Cam distance arbitrarily close to one.

\subsection{Comparison with the quotient}

Fix an open subgroup \(K\le G\). For \(\theta\in G\), consider the shift experiment and its deterministic quotient
\[
           E_\theta=(W,\theta+X),\qquad Q_\theta=\theta+K .
\]
Here \(E_\theta\) denotes the law of the indicated pair and \(Q_\theta\) the point mass at \(\theta+K\). We use the comparison of experiments of Blackwell and Le Cam \cite{Blackwell,LeCam}, with the convention for \(\delta\) in the introduction. For a loss taking values in \([0,1]\), any decision rule for \(Q\) can be simulated from \(E\) with an increase in risk of at most \(\delta(E,Q)+\eta\), for each \(\eta>0\). This follows by composing the rule with an \(\eta\)-optimal kernel.

\begin{theorem}[Bounds for the directed deficiencies]\label{th:decision}
If \(g\le1/288\) and \(K\) is the subgroup in Theorem~\ref{th:inverse}, then
\[
             2\log 2\,\delta(E,Q)+2\delta(Q,E)^2\le\psi(g).
\]
Both coefficients are sharp to first order, with arbitrary relative contributions of the two terms.
\end{theorem}
\begin{proof}
Let \(z(w)\) be a mode of the conditional law of \(X+K\) given \(W=w\). For any open subgroup \(K\), the rule which subtracts \(z(W)\) from the observed coset is minimax. More precisely,
\[
                 \delta(E,Q)=\E[1-\max_z P_W(z+K)] .
\]
This rule has the displayed error at every parameter. Under Haar prior the observation \(\theta+X\) is Haar and independent of the noise and its tag, so no rule has smaller mean error. For any finite probability vector of maximum atom \(p\), entropy is at least \(2\log 2\,(1-p)\) \cite{FM}. For \(p\ge1/2\) take the chord under binary entropy. Otherwise use \(-\log p\ge2\log 2\,(1-p)\). Thus \(2\log 2\,\delta(E,Q)\le A_L\).

In the reverse direction choose a Haar representative of the given coset, and add an independent draw of the tagged noise, reporting its tag. This averages the original noise along \(K\). At every parameter the KL divergence from the original experiment to this simulation is \(D_L\). Pinsker gives \(2\delta(Q,E)^2\le D_L\). Theorem~\ref{th:inverse} completes the bound.

For sharpness take two independent bits. The first noise bit is zero unless a reported flag of probability \(p\) switches it to a fair bit. The other noise bit has probabilities \(1/2+t,1/2-t\) for \(t\ge0\). For small \(p,t\) the selected quotient reports the first parameter bit. The forward error is \(p/2\). The reverse error is \(t\), since two parameters in the same coset have rows at distance \(2t\) and Haar averaging attains the midpoint. Directly,
\[
 g=p(1-p)\log2+h(1/2+2t^2)-h(1/2+t)
     =p\log2+2t^2+O(p^2+t^4).
\]
The two terms on the left of the theorem sum to \(p\log2+2t^2\). Their ratio is arbitrary, and \(\psi(g)\sim g\).
\end{proof}

For the label selected at depth \(\lfloor n/2\rfloor\) in Theorem~\ref{th:prediction}, these two explicit rules work at every depth \(j\ge n\) on the success event. Their errors are at most \(\tau^2 e^{-\kappa j}/(2\log2)\) and \(\tau e^{-\kappa j/2}/\sqrt2\), respectively. The same label can be used after inspecting the branch to choose \(j\).

\paragraph{A general observation model.}
Let the parameter have Haar prior and let \(W\) be any observation with finite mutual information. Apply the inverse theorem to the posterior source \(X=\theta\). Then \(A_L=H(\theta+K\mid W)\) and \(D_L=\calI(\theta;W\mid\theta+K)\). Decode the modal quotient, or simulate \(W\) from its conditional law given the quotient. The proof gives the same inequality with prior-averaged TV. The shift model is what turns both errors into uniform guarantees.

\subsection{Deficiencies for sums of independent noises}

Suppose the observer sees a shifted sum of \(k\) independent noises and all their tags. Use a fixed common \(K\), and write \(D_i,A_i\) for the corresponding costs. Let \(E_{\rm sum}\) be the resulting experiment for the total shift. Then
\begin{equation}\label{eq:product}
 \delta(E_{\rm sum},Q)\le\frac{\sum_i A_i}{2\log2},\qquad
 \delta(Q,E_{\rm sum})\le 2^{k/2-1}\sqrt{\prod_i D_i}.
\end{equation}
The first bound follows from subadditivity of quotient entropy. For the second, fix the tags and put \(P_i^0=P_i*m_K\). Idempotence of Haar averaging gives the cancellation
\[
      P_1*\cdots*P_k-(P_1*\cdots*P_k)*m_K
                        =(P_1-P_1^0)*\cdots*(P_k-P_k^0).
\]
Indeed convolution by \(m_K\) is a projection and so is convolution by \(\delta_0-m_K\). The total mass of the absolute value of a convolution is at most the product of those masses. Dividing by two and averaging over independent tags gives \(2^{k-1}\prod_i\E\TV(P_i,P_i^0)\). Apply Pinsker and Jensen. For \(G=K=\Z/2\) and untagged bit biases \(t_i\), the two possible shifted rows are at distance \(2^k\prod_i|t_i|\). Their midpoint is optimal and \(D_i\sim2t_i^2\), proving sharpness of the second constant for each fixed \(k\).

\subsection{Nonidentifiability from the entropy tree}

\begin{proof}[Proof of Theorem~\ref{th:opposite}]
On \((\Z/2)^d\) use the two flag models of Example~\ref{ex:indistinguishable} with \(p=1-d^{-1/2}\), \(d\ge2\). The rank is zero for both sources. Consider the uniform prior on the shift vector and the zero-one loss for exact recovery. Given the observations, the posterior is uniform on the \(2^{d-k}\) vectors consistent with the \(k\) revealed coordinates. The optimal success probabilities are therefore
\[
 P_{\rm common}=p+(1-p)2^{-d},\qquad
 P_{\rm independent}=\left(\frac{1+p}{2}\right)^d .
\]
The first tends to one and the second to zero. A simulation of the common experiment followed by its optimal decision loses at most the simulation error in success probability. Hence the forward deficiency is at least their difference. Conversely, when the common flag is on, the shift is known and the independent experiment can be generated exactly. This gives reverse error at most \(1-p\) uniformly over shifts.

On \(\T^d\), use the same flags but replace a zero noise bit by an independent uniform draw on \([0,1/4)\) and a fair noise bit by a Haar point. At each node the coordinates are independent conditional on the full side history. More precisely, given all flags at the leaves, the inputs are independent across coordinates and the polar map acts separately on each coordinate. Conditioning on the preceding outputs still factors by coordinate. Each conditional coordinate law uses only that coordinate's flags and past outputs. The marginal distribution of this history is identical for the two flag models. Thus at every word the mean deficit in either model is \(d\) times the one-coordinate deficit. Equality of \(Q\) gives equality of the ranks by Theorem~\ref{th:main}, and the terminal subgroup is trivial. The spectral claim follows from Theorem~\ref{th:ray}.

Use the prior uniform on \(\{0,1/2\}^d\). The two translates of the short arc are disjoint, so the same two success probabilities apply. For the other direction of comparison the simulator need not learn the continuous shift. When the common flag is on, draw fresh independent flags, keep the observations at the selected coordinates and replace all others by fresh Haar points. This is exactly the desired conditional simulation for every shift. The remaining probability is \(1-p\).
\end{proof}

The two experiments have the same marginal flag laws. The entropy at a node is additive conditional on the flags, whereas the probability of simultaneous recovery depends on their joint law. In this example the initial deficit increases with \(d\).
\paperpart{III}{The entropy cost of quotient testing}
\section{Signed recovery and conditional decoding}\label{sec:exchange}

For a shift experiment the overlap of two rows separated by \(z\)
is \(1-d_z\). As the jump tends to zero, \eqref{eq:overlap} makes
this function uniformly close to the indicator of an open subgroup.
We study the cost of representing such an indicator by the normalized
rank of a matrix. Sections~\ref{sec:degenerate} and~\ref{sec:tateapplication}
apply the resulting inequality to polarized experiments and to the
Tate conjecture for divisors, respectively.

Fix a finite abelian group \(G\) and a subgroup \(K\) of index \(N\ge2\).
Presentation entropies in this part are in bits.

\subsection{Simultaneous block representations}

Each symbol \(z\in G\) specifies a list of matrices \(A_i(z)\) on a memory \(M\), including the identity. Work over any field, with all spaces finite-dimensional and nonzero. Assume that for each \(z\) a single change of basis puts the entire list in the form
\[
             A_i(z)=\bigoplus_a I_{u_a(z)}\otimes A_{i,a}.
\]
The tuple \((A_{i,a})_i\) of size \(d_a\) is called type \(a\). The tuples are common to all symbols. The multiplicities \(u_a(z)\) may vanish and the basis may depend on \(z\).

For a uniform symbol \(Z\), sample a type \(T\) in proportion to dimension. Denote entropy and mutual information in bits by \(H_2\) and \(\calI_2\). Write
\[
 p_a(z)=\Pr(T=a\mid Z=z)=\frac{u_a(z)d_a}{\dim M},
 \qquad \bar p_a=\E p_a(Z).
\]
The entropy of the type and one coordinate is
\[
       c_{\rm cell}=H_2(\bar p)+\sum_a\bar p_a\log_2 d_a
                  \ \ge\ H_2(T)\ \ge\ \calI_2(Z;T).
\]
Equivalently, \(c_{\rm cell}\) is the joint entropy of \(T\) and a conditionally uniform coordinate in \(\{1,\ldots,d_T\}\). For the rank bounds under degeneration we also use the entropy of the type and two conditionally independent uniform coordinates,
\begin{equation}\label{eq:kappacell}
 \kappa_{\rm cell}=H_2(T)+2\E\log_2 d_T,\qquad
 c_{\rm cell}\le\kappa_{\rm cell}\le 2c_{\rm cell}.
\end{equation}
We call \(\kappa_{\rm cell}\) the \emph{presentation entropy}.
The marginal entropy \(H_2(T)\) is essential here. A distinct deterministic scalar type for each symbol would have \(H_2(T\mid Z)=0\).

A test acts on an array with \(h\) rows and \(s+1\) columns, where \(h,s\ge1\). It is a fixed sum of tensor products, each using one matrix from the list at each cell and an arbitrary matrix on a common auxiliary space. Only the symbols vary. Let \(R(z)\) be its mean rank divided by its side length when the rows are independent, each uniform subject to having sum \(z\).

For a fixed array, sample types independently at any chosen cells according to their respective \(p_a(z)\). Replace the lists there by their sampled tuples and leave the other cells intact. The expected normalized rank of this smaller test is exactly the original normalized rank. Indeed, the simultaneous decompositions split the whole test as a direct sum over type choices. The relative dimension of each summand, counting copies, is precisely its sampling probability.

\begin{theorem}[Exact tests]\label{th:exactprice}
If \(R(0)=1\) and \(R(z)=0\) for \(z\notin K\), then \(T\) determines \(Z+K\). The minima of \(c_{\rm cell}\) and \(\kappa_{\rm cell}\) are both \(\log_2 N\) for every \(h,s\).
\end{theorem}
\begin{proof}
Suppose \(u,v\) in different cosets share a supported type. Put \(u\) in the first cell of each row and choose the other entries to make each sum zero. Replace every designated \(u\) by \(v\). The new sum in each row is \(v-u\notin K\).

The first matrix is invertible and the second is zero, since every array in the corresponding finite slice has positive probability and the mean ranks are extremal. Choose the shared type at the changed cells and identical supported types everywhere else. The resulting block is the same in both matrices. It would have to be both invertible and zero. Thus the type determines the coset, so \(\calI_2(Z;T)\ge H_2(Z+K)=\log_2 N\).

For equality take scalar letters \(\ind_{\{z+K=b'\}}\) for \(b'\in G/K\), together with the identity. Sum the products selecting first-row quotient strings with sum zero, using identities elsewhere. This gives \(R=\ind_K\) with \(N\) equally likely scalar types.
\end{proof}

\subsection{Noisy tests with signed row sums}

Allow a fixed sign \(\epsilon_i\in\{1,-1\}\) for each row, and
let \(R(z)\) now denote the mean normalized rank for independent
uniform rows of sums \(\epsilon_i z\). Theorem~\ref{th:exactprice}
still holds. In a negative row interchange the roles of \(u\)
and \(v\) in its proof.

Write \(b_0\) for the number of distinct signs. For \(r\ge1\) set
\begin{equation}\label{eq:storage}
 \Gamma(s,r)=\min\left(\{b_0+r/s\}\ \cup\
             \{1+2/L:L\in\Z_{\ge1},\ rL^2\le s\}\right).
\end{equation}
This is an upper bound for the number of stored symbols per label
in the construction below. In particular \(\Gamma(s,r)=1+o(1)\)
when \(r=o(s)\), for every choice of signs.

\begin{theorem}[Signed tests]\label{th:price}
Suppose \(R(z)\le\rho_0<1\) off \(K\). For any integer \(\ell\ge1\) put
\[
  r=h\ell,\qquad e=1-R(0)^\ell+(N-1)\rho_0^\ell .
\]
If \(e\le1/2\), then, with \(h_2\) denoting binary entropy,
\[
 c_{\rm cell}\ \ge\ \calI_2(Z;T)\ \ge\
        \frac{\log_2 N-h_2(e)-e\log_2(N-1)}{\Gamma(s,r)} .
\]
There is no restriction on the memory or auxiliary dimension.
\end{theorem}

\begin{proof}
\emph{Disjoint sums.}
Let \(Q=G/K\) and fix a section \(\sigma:Q\to G\).
At each of \(m\) points \(v\) put \(y_v=\sigma(X_v)\), where the
\(X_v\) are independent uniform labels in \(Q\).
We store \(C\) group elements. For each fixed \(v\) we require
\(r\) disjoint sets of stored cells, each of size at most \(s\),
with sums \(\epsilon_i y_v\), one for each row in each of \(\ell\)
copies of the test. The sets are fixed independently of \(X\).

For the first bound in \eqref{eq:storage} use the recovery lines of
Fazeli, Vardy and Yaakobi \cite[Lemma~7 and Theorem~8]{FVY}, as in
\cite[Section~2]{Tate}. On \(A\times\mathbb F_q\), where
\(|A|=s\), \(A\subseteq\mathbb F_q\) and \(q\ge\max(s,r)\), take
the graphs \(y=ax+b\) of \(r\) distinct slopes and all intercepts.
Assign one slope to each row of each copy. Each line \(D\) thus
has a sign \(\epsilon(D)\). Store \(-\epsilon y_z\) at each point
for each distinct sign \(\epsilon\), and store just one symbol
\(\epsilon(D)\sum_{z\in D}y_z\) per line. Adding to the latter the
corresponding point symbols off \(v\) gives \(\epsilon(D)y_v\).
Lines through \(v\) are disjoint off \(v\), and \(C/m=b_0+r/s\).
For \(s=1\) the singleton lines are indexed by slope. When \(s\) is
a prime power and \(r\le s+1\), one can instead use \(r\) parallel
classes of the affine plane of order \(s\), with \(m=s^2\).

\emph{One point symbol for both signs.}
Fix an integer \(L\ge1\) with \(rL^2\le s\). Put \(w=rL\),
choose a power of two \(w\le q\le 2w\), and now take the points
\[
       A\times\mathbb F_q\times\{1,\ldots,L\},\qquad |A|=w .
\]
Use the same \(r\) slopes in each horizontal layer. Write \(V_z\)
for the vertical fibre through \(z\). Store
\[
 y_z\quad\text{at each point},\qquad
 -\sum_{z\in V}y_z\quad\text{on each fibre},\qquad
 \epsilon(D)\sum_{z\in D}y_z\quad\text{on each line}.
\]
Thus \(m=wqL\le2r^2L^3\) and \(C/m=1+1/L+r/w=1+2/L\).
On a negative line through \(v\), add the \(w-1\) other point
symbols to its line symbol. On a positive line, for each
\(z\in D\setminus\{v\}\) add the \(L\) symbols giving
\[
          -\sum_{z'\in V_z}y_{z'}+
                     \sum_{z'\in V_z\setminus\{z\}}y_{z'}=-y_z .
\]
This uses \(1+(w-1)L\le rL^2\) cells including the line.
All off-centre points of the lines through \(v\) lie in the same
horizontal layer and have distinct projections onto the first two
coordinates. Their fibres are therefore disjoint. This proves the
required disjointness also between rows of opposite signs.

\emph{Masks and guesses.}
Choose a construction attaining \(\Gamma(s,r)\). Add a fresh
independent uniform mask \(b_c\in G\) to each stored value, obtaining
the symbol \(Z_c\). Given the stored symbols sample their types
\(J_c\) independently by dimension. Write \(J=(J_c)_c\).
For a guess \(j\in Q\) at \(v\), use the masked symbols on a
recovery set \(I\) of sign \(\epsilon_i\), pad with \(s-|I|\)
independent uniform symbols \(u_a\), and append
\[
             -\epsilon_i\sigma(j)-\sum_{c\in I} b_c-\sum_a u_a .
\]
The padding is fresh for each row and point and shared across guesses.
Write \(B\) for all masks and padding, independent of \(X\).
The row sum is \(\epsilon_i(\sigma(X_v)-\sigma(j))\).
Conditional on \(X\), the first \(s\) entries are independent uniform
symbols and the last is determined by the sum. Under this conditioning
the \(r\) rows for a fixed point and guess are independent by disjointness.

Tensor the \(\ell\) tests with separate auxiliary spaces. Use
the sampled tuples on the stored cells and the full memories for
the padding and final entries, which are known from \(B,v,j\).
The resulting normalized rank \(a_{v,j}\) is computable from
\(J,B,v,j\). By the block identity and multiplicativity of rank,
\[
          \E[a_{v,j}\mid X]=R(\sigma(X_v)-\sigma(j))^\ell .
\]
Choose a label maximizing \(a_{v,j}\), breaking ties arbitrarily. On the error event, at least one incorrect label has score at least that of the true label. Hence
\[
   \ind_{\{\widehat X_v\ne X_v\}}
             \le 1-a_{v,X_v}+\sum_{j\ne X_v}a_{v,j}.
\]
Taking expectations bounds each error probability by \(e\). We need no independence across guesses and no simultaneous success over points.

\emph{Mutual information bound.}
By Fano's inequality,
\[
 H_2(X_v\mid J,B)\le h_2(e)+e\log_2(N-1).
\]
Indeed, the error indicator has entropy at most \(h_2(e)\). Conditional on this indicator and \((J,B)\), there is one possible value on success and at most \(N-1\) on failure. Since the labels are independent and uniform even given the masks, conditional subadditivity gives
\[
 m\bigl(\log_2 N-h_2(e)-e\log_2(N-1)\bigr)
                         \le \calI_2(X;J\mid B).
\]
Every stored symbol is marginally uniform. Given \(X,B\) the symbols are fixed and the type draws independent. Consequently
\[
 \begin{aligned}
 \calI_2(X;J\mid B)
   &=H_2(J\mid B)-H_2(J\mid X,B)\\
   &\le\sum_c \bigl(H_2(J_c)-H_2(J_c\mid Z_c)\bigr)
    = C\,\calI_2(Z;T).
 \end{aligned}
\]
Dividing by \(C\) proves the theorem.
\end{proof}

\paragraph{Sharpness.}
If \(h\ell=o(s)\) and
\(\ell(1-R(0))+(N-1)\rho_0^\ell=o(1)\), then
\[
                        \calI_2(Z;T)\ge(1-o(1))\log_2 N .
\]
The scalar construction of Theorem~\ref{th:exactprice} attains
\(\log_2 N\) for any prescribed signs. For example, with \(h\)
and \(0<\rho_0<1\) fixed, \(N\to\infty\), \(\log N=o(s)\)
and \(1-R(0)=o(1/\log N)\), one may take
\(\ell=\lceil 2\log N/\log(1/\rho_0)\rceil\).
\section{The sharp cost of addition}\label{sec:addition}

The disjoint sums of Section~\ref{sec:exchange} will allow us to turn
a test on \(n\) labels into addition on a group of order \(N^n\).
The following theorem gives the cost of this operation even if the
block decomposition is lost on taking a limit.

Let \(A,B\) be registers of dimensions \(a,b\) over an algebraically
closed field \(k\). For an endomorphism \(E\) of a nonzero space \(V\)
write \(\rho(E)=\operatorname{rank}(E)/\dim V\).
A block operator on \(A\otimes B\) has,
after a change of basis on \(A\), the form
\[
 P=\bigoplus_j I_{v_j}\otimes P_j,\qquad
 A=\bigoplus_j k^{v_j}\otimes k^{d_j},\qquad
 P_j\in\operatorname{End}(k^{d_j}\otimes B).
\]
Omit terms of zero multiplicity.
Write
\[
 p_j=\frac{v_jd_j}{a},\qquad
 l_j=\log_2(1/p_j)+2\log_2 d_j,\qquad
 \kappa(P)=\sum_j p_j l_j .
\]
The cost is attached to the specified decomposition. It is additive
for tensor products with the product decomposition.
It is the operator analogue of \eqref{eq:kappacell}.

\begin{theorem}[Addition under degeneration]\label{prop:degadd}
Let \(F\) be a finite abelian group with \(m=\log_2|F|\to\infty\).
Suppose \(A\) and \(B\) each contain a tensor factor \(k[F]\).
Let \(U\) be the linear extension of \((x,y)\mapsto(x,y+x)\) on
these factors, acting as the identity on the others. Suppose \(U\)
lies in the Zariski closure of operators
\[
           P+E,\qquad \kappa(P)\le c,\qquad \rho(E)\le\gamma .
\]
Put \(D=(\log_2 a)/m\ge1\). If \(\gamma D^j\to0\) for each fixed
integer \(j\ge0\), then
\[
                           \liminf c/m\ge1 .
\]
The bound is sharp. There is no restriction on \(b\).
\end{theorem}

For example, when \(a\le |F|^{O(1)}\) it suffices that
\(\gamma=o(1)\). We allow larger \(a\) to treat overlap functions
on a fixed quotient with increasing memory dimension.

\subsection{Propagation of differences}

We recall the properties of the Euclidean tensor theorem that we need.
Associate to a tensor with its indices placed at points of the plane its
value \(H\) in the normalization of \cite[Theorem~1.1]{Euclidean}. This notation is
local to the proof. A wire of dimension \(r\) is the tensor
\(\sum_{i=1}^r e_i\otimes e_i\) with its two indices at the endpoints.
Its value is the length of the segment times \(\log_2 r\).
Values add on tensor products and cannot increase under local linear
maps, including contractions of indices at the same point. They are
unchanged under isometries of the placement, and dilation by a
positive scalar multiplies the value by that scalar. In particular a network
of local linear maps has value at most the sum of the values of its
internal wires. A common \(r\)-valued index copied at several points
has value \(w\log_2 r\), where \(w\) is half the perimeter of their
convex hull, with \(w\) equal to the length for a segment.

For a fixed set of external points of positive width \(w\), the
functional \(2^{H/w}\) is additive on direct sums. Since addition is a
restriction of direct sum,
\begin{equation}\label{eq:geosum}
 2^{H(\sum_i U_i)/w}\le\sum_i2^{H(U_i)/w},\qquad H(0)=-\infty .
\end{equation}
An upper bound \(H\le C\) persists on the Zariski closure
\cite[Lemma~2.1]{Euclidean}. Indeed, in ambient dimension \(D\),
the \(n\)-th tensor power of a point in the closure belongs to the
span of the powers of the original set, by polynomiality. This span
has dimension at most \(\binom{n+D-1}{D-1}\) by expansion in
coordinate monomials. Apply \eqref{eq:geosum} to a basis of powers,
divide by \(n\) and let \(n\to\infty\) with the format fixed.

Identify a linear map with its coefficient tensor, taking dual spaces
at the inputs. Consider the linear extension of addition
\[
           (x,y)\longmapsto(x,y+x),\qquad x,y\in F .
\]
The first register is the control and the second is the target.
Place their input and output indices at the ends of the intervals
\[
       [0,1]\times\{u\},\qquad [p,p+v]\times\{0\},
       \qquad 0<p<p+v<1,\quad u>0 ,
\]
respectively, with inputs on the left. Denote the value of the
tensor by \(L_{p,v}(u)\). Set
\[
 d_u(x)=\sqrt{x^2+u^2}-x \qquad (x>0).
\]
The short target interval will allow one family of differences to
travel a vertical distance \(u\) in horizontal distance only \(p+2v\).

\begin{lemma}\label{lem:chainprice}
For the above placement,
\[
 L_{p,v}(u)\ge
 m\left(1+v+\frac{d_u(p+2v)+d_u(2-p)}2\right).
\]
\end{lemma}
\begin{proof}
At heights \(iu\), \(1\le i\le n\), place registers with values
\(x_i\in F\), and put \(x_0=x_{n+1}=0\). In round \(j\), starting
at \(j=0\), replace
\[
                   x_i\longmapsto x_{i-1}+x_{i+1}-x_i
\]
at all sites with \(i+j\) odd. The other sites are controls.
Negate each target locally, then add its left and right neighbours
in that order. The controls are unchanged, so their two uses can
be ordered independently of the additions at the targets, provided
the resulting network is acyclic.

\emph{Placement of the gates.}
Put \(T=1+v\), \(g=1-p-v\). In round \(j\) centre the interval
at site \(i\) at
\[
                        t_{j,i}=jT-ig .
\]
Use half-length \(v\) at a target and \(1\) at a control. Consecutive
intervals at a fixed site meet end to end since their half-lengths
sum to \(T\). For a target centred at \(t\), the two additions use
the following intervals, with the heights suppressed:
\[
\begin{array}{c|cc}
     &\text{control}&\text{target}\\ \hline
 \text{left neighbour} &[t+g-1,t+g]&[t-v,t]\\
 \text{right neighbour}&[t-g,t-g+1]&[t,t+v].
\end{array}
\]
Indeed, the left neighbour is centred at \(t+g\) and the right
neighbour at \(t-g\). Each control uses its first half for the
target on its right and its second half for the target on its left.
Thus the first additions form a matching and so do the second.
The two placements are related by a half-turn about the midpoint
of the target interval and reversal of both registers. Transposing
the permutation matrix replaces addition by subtraction, which
has the same value by negating the control at both ends.
Since \(1-g-v=p\), both gates have value \(L_{p,v}(u)\).
Each round uses \(n-1\) gates and two unpaired half-intervals at
the boundary, each of value at most \(m\).

\emph{Propagation.}
In the coordinates \(z_i=x_i-x_{i-1}\), \(1\le i\le n+1\), an
update at \(i\) interchanges \(z_i,z_{i+1}\) and fixes the other
differences. After \(R\) rounds, each difference initially at
\(R+1\le i\le n-R\) has travelled \(R\) sites to the right for odd
\(i\), and \(R\) sites to the left for even \(i\). Take \(n,R\) even
and \(n>2R\). Write \(a_i\) for the left endpoint at site \(i\)
in the first round. The final right endpoint there is \(a_i+RT\).
Since \(i\) and \(i\pm R\) have the same parity,
\(a_{i\pm R}=a_i\mp Rg\). Thus the horizontal distances travelled
are \(R(T-g)=R(p+2v)\) and \(R(T+g)=R(2-p)\), respectively.

To realise the first \(n\) differences as external inputs, take
partial sums along the input boundary, using one wire of dimension
\(|F|\) between successive endpoints. Recover the first \(n\)
differences along the output boundary in the same way, by subtraction.
Each boundary wire has length at most \(\sqrt{4+u^2}\), since
\(|a_{i+1}-a_i|\le g+1-v\le2\). The remaining difference is
determined by \(\sum_{i=1}^{n+1}z_i=0\).
Fix unused inputs to zero and contract unused outputs with the
all-ones covector. The computation on basis elements is deterministic,
so this leaves a product of \(n-2R\) independent wires, half in
each direction. Consequently
\[
\begin{aligned}
 &(n-2R)Rm\left(T+\tfrac12 d_u(T-g)+\tfrac12 d_u(T+g)\right)\\
 &\hspace{12mm}\le R\big((n-1)L_{p,v}(u)+2m\big)
                           +2(n-1)m\sqrt{4+u^2}.
\end{aligned}
\]
Divide by \(nR\), let \(n\to\infty\), and then let \(R\to\infty\).
\end{proof}

\subsection{Block operators and errors}

Use the same placement for \(A,B\), now allowing
\(0\le p<p+v\le1\), and set \(C_v=\log_2 a+v\log_2 b\).

\begin{lemma}\label{lem:pricedblock}
For \(x\in[p,p+v]\cap(0,1)\) put
\[
           \alpha_x(u)=\tfrac12\big(d_u(x)+d_u(1-x)\big).
\]
If \(l_j\le\tau\) on every block on which \(P\) is nonzero, then
\[
                         H(P)\le C_v+\alpha_x(u)\tau .
\]
\end{lemma}
\begin{proof}
A block index is needed at the two ends of \(A\) and at \((x,0)\).
The triangle formed by these three points has half-perimeter
\(1+\alpha_x(u)\). The two wires from the ends of \(A\) to \((x,0)\)
have total length \(1+2\alpha_x(u)\). This accounts for the two
coefficients in \(l_j\).

More precisely, expand \(P^{\otimes n}\) by sequences of nonzero
blocks and group them by their empirical distribution \(\nu\).
For a fixed \(\nu\) there are at most \(2^{nH_2(\nu)}\) such sequences.
Copy the sequence index to the three indicated sites. Conditional on
this index, the multiplicity space has dimension
\(\prod_j v_j^{n\nu_j}\) and passes directly between the ends of \(A\).
The remaining space, of dimension \(\prod_j d_j^{n\nu_j}\), passes
through \((x,0)\), where the corresponding product of the
\(P_j\)'s acts jointly with \(B^{\otimes n}\). The wires of \(B\)
on the two sides of this point have total length \(v\).
The sequence index
determines all reorderings of tensor factors. The two endpoint maps
embed into the prescribed summands, with the dual maps on input.
This realizes the entire sum for that \(\nu\).

Writing \(\alpha=\alpha_x(u)\), the resulting value divided by \(n\)
is at most
\[
 \begin{aligned}
 &v\log_2 b+\sum_j\nu_j\log_2 v_j+
       (1+2\alpha)\sum_j\nu_j\log_2 d_j+(1+\alpha)H_2(\nu)\\
 &\hspace{12mm}= C_v+\alpha\sum_j\nu_j l_j
                      -(1+\alpha)D_2(\nu\Vert (p_j)_j)
       \le C_v+\alpha\tau ,
 \end{aligned}
\]
where \(D_2\) is relative entropy in bits. The number of empirical
distributions is polynomial in \(n\) for the fixed operator. Apply
\eqref{eq:geosum} and let \(n\to\infty\).
\end{proof}

For the error term we use the factorisation through the image
from \cite[Section~2.6]{Tate}. If \(\rho(E)\le\gamma\), where
\(\gamma>0\), and \(p\le x<y\le p+v\) with \(0<x<y<1\), then
\begin{equation}\label{eq:priceerror}
 H(E)\le C_v+\big(d_u(x)+d_u(1-y)\big)\log_2 a
                         +(y-x)\log_2\gamma .
\end{equation}
Indeed, bring the two inputs to \((x,0)\), transmit the image
index to \((y,0)\) and distribute the outputs. The middle wire has
dimension at most \(\gamma ab\), and the other two horizontal
wires have total length \(v-(y-x)\). Only \(\log_2 a\) occurs
in the excess length term.

\subsection{Comparison of the two bounds}

\begin{proof}[Proof of Theorem~\ref{prop:degadd}]
By increasing \(\gamma\) to at least \(e^{-mD}\) we may assume
\(\gamma>0\). First suppose that \(l_j\le\tau\) on the nonzero
blocks of every approximant. Fix \(0<p<p+v<1\) and put
\(u=(mD)^{-1/2}\). The unused factors of \(A\) and \(B\) pass
through unchanged. Lemma~\ref{lem:chainprice} gives
\[
 H(U)\ge C_v+\tfrac m2\big(d_u(p+2v)+d_u(2-p)\big).
\]
Since \(d_u(t)\le u^2/(2t)\) for \(t>0\) and \(u^2\log_2 a=1\),
\eqref{eq:priceerror} with \(x=p,\ y=p+v\) gives
\[
              H(E)-C_v\le O_{p,v}(1)+v\log_2\gamma .
\]
The half-perimeter of the four external sites lies between one
and three for large \(m\). Applying \eqref{eq:geosum} with
Lemma~\ref{lem:pricedblock} at \(x=p\), and using
\(\log(1+t)\le t\), gives
\[
 H(P+E)\le C_v+\alpha_p(u)\tau+O_{p,v}(\gamma^{v/3}).
\]
Here \(\tau\ge0\), and \(D\gamma^{v/3}\to0\) by hypothesis.
The upper bound is uniform and passes to the Zariski closure.
Multiplying the comparison by \(2D\), we obtain
\[
 mD\big(d_u(p+2v)+d_u(2-p)\big)
 \le D\big(d_u(p)+d_u(1-p)\big)\tau+o(1).
\]
For fixed \(t>0\), \(mD\,d_u(t)\to 1/(2t)\). Thus
\[
 \liminf\frac{\tau}{m}\ \ge\
 \frac{(p+2v)^{-1}+(2-p)^{-1}}{p^{-1}+(1-p)^{-1}} .
\]
Take \(v=p^2\) and then let \(p\downarrow0\). The right hand side
tends to one. The order of the limits ensures that the term
\(v\log_2\gamma\) has already tended to \(-\infty\) for each placement.

To pass from the pointwise bound to entropy take
\(q=\lceil\gamma^{-1/2}\rceil\). The power map is polynomial and
the relative rank of \((P+E)^{\otimes q}-P^{\otimes q}\) is at
most \(q\gamma\) by telescoping. Under the dimension law of the
product decomposition, the \(q\) costs \(l_j\) are independent
draws with mean at most \(c\), each in \([0,2mD]\), since
\(l_j=\log_2(ad_j/v_j)\). Set \(P^{\otimes q}\) to zero on the
blocks where their sum exceeds \(q(c+m q^{-1/4})\).
By Chebyshev's inequality the discarded dimension fraction is at
most \(4D^2q^{-1/2}\). This also bounds the additional relative
rank error. The total error bound
\(\gamma'=q\gamma+4D^2q^{-1/2}\) still satisfies
\(\gamma'D^j\to0\) for every fixed \(j\).

These changes are made on each approximant before taking closure.
By continuity of the power map, \(U^{\otimes q}\) lies in the
closure of the resulting block operators plus errors. It implements
addition on \(F^q\), with \(qm\) bits and the same ratio \(D\).
The pointwise bound applied with \(\tau=q(c+m q^{-1/4})\)
gives \(\liminf c/m\ge1\).

For equality, decompose \(A\) according to its group coordinate.
On each of the \(|F|\) equally weighted types the operator on \(B\)
is a fixed translation, with \(d_j=1\). This gives \(\kappa(U)=m\).
\end{proof}

A bound for products of block operators implementing exchange is
given in Appendix~\ref{app:exchange}.
\section{Quotient tests under perturbation and specialization}\label{sec:degenerate}

We now allow the two operations in the simultaneous approximation of
\cite[Definition~2.3]{Tate}. Fix the common list of tuples and the
multiplicities \(u_a(z)\) as in Section~\ref{sec:exchange}. For each symbol \(z\), suppose that the
tuple of letters belongs to the Zariski closure of the tuples
\begin{equation}\label{eq:borderletters}
 \left(C_z\left(\bigoplus_a I_{u_a(z)}\otimes A_{i,a}\right)C_z^{-1}
                  +E_i(z)\right)_i,\qquad
 \operatorname{codim}\bigcap_i\ker E_i(z)\le\eta_z\dim M .
\end{equation}
We write \(k\) for the coefficient field. The identity letter is unchanged. The basis change \(C_z\) is common to
all letters of the symbol. All closures are taken over an algebraically
closed field, to which we may extend scalars without changing ranks.
If the multiplicities are allowed to vary, there are only finitely many
choices at a fixed dimension. Since the closure of a finite union is the
union of the closures, we may fix one choice for each symbol.
In particular \(\kappa_{\rm cell}\) is computed on the chosen
presentation before perturbation and specialization.

For a uniform symbol \(Z\) write \(\bar\eta=\E\eta_Z\).
The rank estimates may themselves be averaged over each coset.
Write
\[
             R_K(z)=\frac{1}{|K|}\sum_{a\in K}R(z+a),
       \qquad D_M=1+\frac{\log_2\dim M}{\log_2 N}.
\]
Thus \(R_K\) depends only on the quotient label. A bound on the
mean rank over all shifts within a coset will suffice even if a
particular shift, such as zero, is exceptional.

\begin{theorem}[Sharp presentation entropy]\label{th:degrank}
Let \(s,h,\ell\ge1\) be integers, \(r=h\ell\), and suppose
\(R_K(z)\le\rho_0<1\) for \(z\notin K\). Put
\[
               e=1-R_K(0)^\ell+(N-1)\rho_0^\ell .
\]
If
\begin{equation}\label{eq:degerror}
  r=o(s),\qquad D_M^j\big(r^2e+r^4\bar\eta\big)=o(1)
                          \quad\text{for each fixed integer } j\ge0,
\end{equation}
then every presentation \eqref{eq:borderletters} satisfies
\[
                  \kappa_{\rm cell}\ge (1-o(1))\log_2 N .
\]
The leading constant is optimal for every choice of row signs.
The auxiliary dimension is unrestricted, and the characteristic may
divide \(N\).

If \(r=O(s)\), \(s^2\log_2 N\to\infty\) and
\(D_M^j s^2(e+sr\bar\eta)=o(1)\) for every fixed \(j\ge0\), then
\[
              \Gamma(s,r)\,\kappa_{\rm cell}\ge(1-o(1))\log_2 N .
\]
Both conclusions also hold with \(R\) throughout in place of \(R_K\).
\end{theorem}

For polynomial memory dimension in \(N\), \(D_M\) is bounded
and the error conditions reduce to their \(j=0\) cases.
The quantity \(\kappa_{\rm cell}\) cannot in general be replaced by
\(\calI_2(Z;T)\), even for scalar types (Example~\ref{ex:scalar}).

\subsection{From the rank test to addition}

We combine the disjoint sums of Section~\ref{sec:exchange} with
the two products of \cite[Sections~2.3--2.4]{Tate}. Their quotient
will implement the addition of Theorem~\ref{prop:degadd}.

\begin{proof}[Proof of Theorem~\ref{th:degrank}]
Write \(Q=G/K\). Use either construction in the proof of
Theorem~\ref{th:price}, with point set \(\Pi\) of size \(n\),
\(C\) stored cells, and at most \(k_*\le s\) stored entries in
each row. We first show that
\begin{equation}\label{eq:codebound}
            C\kappa_{\rm cell}\ge(1-o(1))n\log_2 N
\end{equation}
provided
\[
 n\log_2 N\to\infty,\qquad C=O(n),\qquad
                   D_M^j n(e+rk_*\bar\eta)=o(1)\quad(j=0,1,\ldots).
\]
Put \(F=Q^\Pi\), \(m=n\log_2 N\). For \(x\in F\), use the
encoding of that proof, with labels \(x_z\), section \(\sigma\),
independent cell masks and independent padding. Use registers
\[
 A=k[F]\otimes M^{\otimes C},\qquad
 B=k[F]\otimes
          \bigotimes_{v\in\Pi}(W\otimes M^{\otimes h(s+1)})^{\otimes\ell},
\]
where \(W\) is the auxiliary space of the test. The additional
memories in \(B\) supply all entries known from the masks, padding
and guess. Unused factors carry identities. In particular
\(\log_2\dim A=m+C\log_2\dim M=O(mD_M)\).

For each point and each of the \(\ell\) copies, choose a uniform
\(a\in K\) independently of the other choices. In row \(i\) of that
copy add \(\epsilon_i a\) to the last entry. Use the same \(a\)
for all rows of that copy and for all guesses. This change only
affects a known entry. For the assertion about \(R\) take \(a=0\)
instead. Write \(\widetilde R=R_K\) or \(R\), respectively.
For each \(v\in\Pi\) and \(j\in Q\), tensor the \(\ell\) tests for
that guess to obtain an operator \(P_{v,j}\), diagonal in the message
index \(x\) and acting trivially on the second group register.
As before, the masks include the padding and these shifts. For fixed \(x\),
\[
 \E_{\rm masks}\rho(P_{v,j}|_x)
            =\widetilde R(\sigma(x_v)-\sigma(j))^\ell .
\]
Conditional on the shift of one copy and on \(x\), its rows are
independent and uniform on the signed slices for
\(\sigma(x_v)-\sigma(j)+a\). Averaging first within each copy
and then over its shift gives the formula by independence across
copies. Only the stored symbols will be approximated.

Let \(S_{v,j}\) translate the second group register by \(j\) in
coordinate \(v\). In the same fixed order form
\[
          \Phi=\prod_v\sum_j P_{v,j},\qquad
          \Psi=\prod_v\sum_j S_{v,j}P_{v,j}.
\]
On each summand \(x\) retain only \(j=x_v\) at position \(v\),
obtaining \(\Phi_0,\Psi_0\). Then \(\Psi_0=U\Phi_0\), where \(U\)
is addition on \(F\). By subadditivity of rank and telescoping,
each of \(\rho(\Phi-\Phi_0)\), \(\rho(\Psi-\Psi_0)\) is bounded by
\[
        w=\E_x\sum_v\sum_{j\ne x_v}\rho(P_{v,j}|_x),
\]
where \(x\) is uniform. Similarly \(1-\rho(\Phi_0)\le
f:=\E_x\sum_v(1-\rho(P_{v,x_v}|_x))\). In particular
\[
 \E_{\rm masks} w\le n(N-1)\rho_0^\ell,\qquad
 \E_{\rm masks} f=n(1-\widetilde R(0)^\ell).
\]

For each \(v\) let \(I_v\) consist of the at most \(rk_*\) stored
cells in its comparison, the same for every guess, and write \(Z_c(x)\)
for their stored symbols. For fixed masks define
\[
             d=\E_x\sum_v\sum_{c\in I_v}\eta_{Z_c(x)} .
\]
For an approximating tuple in \eqref{eq:borderletters}, removing
the perturbations changes each product by relative rank at most \(d\).
Indeed, at a fixed \(v,x\) the tensor product of the common kernels
works for the whole sum over guesses. We then telescope over \(v\).
Neither invariance of the kernels under earlier factors nor a factor
counting the guesses is needed. Uniform marginals give
\(\E_{\rm masks}d\le nrk_*\,\bar\eta\).

For the unperturbed pair, conditional on \(x\), sample the types
\(J_c\) of all \(C\) cells independently by dimension. Let \(J=(J_c)_c\).
The two products have a common block presentation on \(A\), with
type \(J\) and block dimension \(\prod_c d_{J_c}\). Indeed, once
the types are fixed, every stored letter is fixed on the indicated
block and every guess letter depends only on the masks and the guess.
Equal tuples of types on different message summands can therefore be
grouped together. The dimension law is the law just described, with
\(x\) uniform. Denote the masks collectively by \(\mathcal B\). If \(K(b)\) is
the common block cost for fixed masks \(b\), then
\[
 \begin{aligned}
 \E K(\mathcal B)
 &=H_2(J\mid\mathcal B)+2\sum_c\E\log_2 d_{J_c}\\
 &\le \sum_c \big(H_2(J_c)+2\E\log_2 d_{J_c}\big)
 = C\kappa_{\rm cell}.
 \end{aligned}
\]
The last equality uses the uniform marginal of each symbol after
averaging the masks.
Let \(\Delta=n(e+rk_*\bar\eta)\). Then
\(\E(w+f+d)\le\Delta\). Outside a set of masks of probability at
most \(\sqrt\Delta\) we have \(w+f+d\le\sqrt\Delta\), including
the case \(\Delta=0\). Choose masks there for which the common
block cost is at most \(C\kappa_{\rm cell}/(1-\sqrt\Delta)\).

It remains to pass from this pair to one operator in the closure.
Complete \(\Phi_0\) to an invertible \(P\) at relative rank cost at
most \(f\), by mapping its kernel isomorphically to a complement of
its image. Then \((P,UP)\) lies in the closure of pairs
\[
                   (V+E,V'+E'),\qquad
                   \rho(E),\rho(E')\le d+w+f ,
\]
where \(V,V'\) have the common block presentation above. To see this,
apply the polynomial product formulas to the simultaneous approximants,
remove their perturbations at the stated cost, and add the fixed
corrections \(P-\Phi,UP-\Psi\). The latter have relative ranks at
most \(w+f\). The finite product of the approximating sets is dense
in the product of their closures, as follows by testing polynomials
in one tuple at a time.

Restrict to the open set where \(V+E\) is invertible. This preserves
\((P,UP)\) in the closure. Complete \(V\) blockwise to an invertible
\(\widetilde V\), identically on every copy of a type. The rank cost
is \(1-\rho(V)\le\rho(E)\). The identity for the difference of two
inverses gives
\[
 \rho\big((V'+E')(V+E)^{-1}-V'\widetilde V^{-1}\big)
                         \le 2\rho(E)+\rho(E').
\]
The quotient map \((X,Y)\mapsto YX^{-1}\) is regular on this open
set. Consequently \(U\) is in the closure of block operators of the
same cost plus errors of relative rank at most \(3\sqrt\Delta\).
Since \(D_M^j\sqrt\Delta=o(1)\) for every fixed \(j\), the
hypotheses of Theorem~\ref{prop:degadd} hold. This gives
\(C\kappa_{\rm cell}\ge(1-o(1))m\), proving \eqref{eq:codebound}.

Under \eqref{eq:degerror}, choose an integer \(L\to\infty\) so
slowly that \(rL^2\le s\) and, for every fixed integer \(j\ge0\),
\[
                  D_M^j(L^3r^2e+L^5r^4\bar\eta)=o(1).
\]
Indeed for each fixed \(L\) one may impose these bounds with right
side \(1/L\) simultaneously for \(0\le j\le L\) sufficiently far
along the sequence. Increase \(L\) in successive stages.
The construction with vertical fibres has \(r^2L^3\le n\le2r^2L^3\),
\(k_*\le rL^2\) and \(C/n=1+2/L\). This proves the first assertion.
For equality, take the scalar quotient indicators of
Theorem~\ref{th:exactprice}. Their presentation has
\(H_2(T)=\kappa_{\rm cell}=\log_2 N\), with no errors.

For the second assertion take a construction attaining
\(\Gamma(s,r)\). In the first construction choose the field order
between \(\max(s,r)\) and \(2\max(s,r)\), so \(n\asymp s^2\).
In the second take \(L=\lfloor\sqrt{s/r}\rfloor\), so
\(n\asymp r^2L^3=O(s^2)\). In either case \(n\log_2 N\to\infty\)
and \(D_M^j n(e+rk_*\bar\eta)=o(1)\) for every fixed \(j\). Apply \eqref{eq:codebound}.
\end{proof}
\subsection{The cost of reproducing the overlap}\label{sec:operational}

We now return to the original compact group \(G\). For the source at
a word \(w\), write \(P^{(w)}_{W_w}\) for its conditional law. The
common mass of the rows of the corresponding shift experiment at
parameters \(0,z\) is
\[
 O_w(z)=1-\E\TV(P^{(w)}_{W_w}+z,P^{(w)}_{W_w}).
\]
Here the expectation is over the tag at this node. We write
\(O_n=O_{w_n}\) on a branch. In this subsection \(Q,\Lambda,r\)
again denote the measure, terminal subgroup and rank of
Theorem~\ref{th:main}.

\begin{definition}[Approximation of the overlap]
At depth \(n\), a test uses a continuous finite quotient
\(\pi_n:G\to F_n\), a signed array with \(h\) rows and \(s_n+1\)
columns, and a presentation \eqref{eq:borderletters} on \(F_n\).
We fix \(h\ge1\) and its signs, and let \(s_n\to\infty\).
The response \(R_n(z)\) is the mean normalized rank on independent
uniform rows of sums \(\epsilon_i\pi_n(z)\). Its cost \(\kappa_n\)
is \eqref{eq:kappacell} for a uniform symbol of \(F_n\).
The quotient may be trivial. There is no bound on the auxiliary
dimension or on the number of summands.

Put \(B_n=1+\log_2\dim M_n\). Along a branch the tests are
\emph{admissible} if \(\log B_n=o(n)\) and, for every fixed
integer \(j\ge0\),
\begin{equation}\label{eq:calibration}
 B_n^j\left(\bar\eta_n+\int_G|R_n(z)-O_n(z)|\,dm_G(z)\right)
                              \longrightarrow0 .
\end{equation}
A rule assigns a test to each finite word, using only that word
and the initial source. It is admissible if these conditions hold
on almost every fair branch.
\end{definition}

For bounded memory dimension it suffices that both errors tend to
zero. Polynomial memory dimension in \(n\) and errors \(O(n^{-\alpha})\)
for any \(\alpha>0\) also suffice. Neither the quotient used by the
test nor the dimensions of its blocks are prescribed by the source.

\begin{proof}[Proof of Theorem~\ref{th:operational}]
\emph{The limiting overlap.}
Fix \(0<\xi<-\log\lambda\) with \(\lambda\) as in
Theorem~\ref{th:prediction}. The probability that the prediction at
time \(m\) exists and succeeds at every later depth tends to one.
Thus almost every fair branch belongs to at least one of these
events. The successful prediction must be \(\Lambda\) by
\eqref{eq:separation}, and on this branch
\[
     g_n\le C_\Lambda(n)\le V_\Lambda(n)^2
                  \le C(\omega)e^{-2\xi n}
\]
by \eqref{eq:gcost}. For all sufficiently large \(n\) the subgroup
selected by Theorem~\ref{th:inverse} has annihilator \(\Lambda\),
again by \eqref{eq:separation}. With \(K=\Lambda^\perp\),
\eqref{eq:overlap} therefore gives
\begin{equation}\label{eq:uniformoverlap}
             \|O_n-\ind_K\|_\infty=O_\omega(e^{-\xi n}).
\end{equation}

\emph{Lower bound for all approximations.}
Fix any such branch. The index \(N=[G:K]=|\Lambda|\) is fixed
along it. Combine \eqref{eq:calibration}, \eqref{eq:uniformoverlap} and
\(\log B_n=o(n)\) to obtain
\[
      B_n^j(\bar\eta_n+\delta_n)\to0,\qquad
      \delta_n=\int_G|R_n-\ind_K|\,dm_G ,
      \qquad j=0,1,\ldots .
\]
In fact the limiting subgroup can be recovered from any such
responses. By translation invariance and the triangle inequality,
\[
 \left|\|R_n(\cdot+z)-R_n\|_1-\frac{2}{N}\ind_{G\setminus K}(z)\right|
                  \le 2\delta_n
\]
uniformly in \(z\), since distinct cosets are disjoint.
As \(\int R_n\,dm_G\to1/N\), for all large \(n\) we have
\[
 K=\left\{z:\|R_n(\cdot+z)-R_n\|_1<\int R_n\,dm_G\right\}.
\]
In particular \(\ker\pi_n\subseteq K\) eventually. For \(N=1\) the
cost bound is immediate. Otherwise put
\[
        H_n=F_n,\qquad K_n=\pi_n(K),\qquad [H_n:K_n]=N .
\]
Each \(K_n\)-coset has mass \(1/N\). Since ranks lie in \([0,1]\)
after normalization, the coset averages of the response on \(H_n\) satisfy
\[
  1-(R_n)_{K_n}(0)\le N\delta_n,\qquad
  \max_{z\notin K_n}(R_n)_{K_n}(z)\le N\delta_n .
\]
Apply Theorem~\ref{th:degrank} with \(\ell=1\). Its error \(e\)
is at most \(N^2\delta_n\) for all large \(n\), its row count is \(h=o(s_n)\), and
\(D_M\le B_n\). Thus every admissible approximation on this branch
satisfies
\[
                        \liminf_n\kappa_n\ge\log_2|\Lambda|.
\]
The exceptional set of branches in this implication depends only
on the source.

\emph{Attainment using only the prefix.}
At depth \(n\) use the prediction \(L_n\) from
Section~\ref{sec:prediction} if it exists, and the trivial dual
subgroup otherwise. Use the scalar indicators on \(G/L_n^\perp\)
from Theorem~\ref{th:exactprice}, including the constant test when
\(L_n\) is trivial. The response is \(\ind_{L_n^\perp}\), the
memory dimension is one and \(\bar\eta_n=0\). Almost surely
\(L_n=\Lambda\) eventually, so \eqref{eq:uniformoverlap} proves
admissibility. Equation~\eqref{eq:uniformoverlap} also gives
\(\int O_n\,dm_G\to m_G(K)=1/N\), including when \(N=1\).
In particular the costs
\(\kappa_n^*=\log_2|L_n|\) converge almost surely to
\(\mathcal C=\log_2|\Lambda|\).

For convergence in mean put \(Y=\log|\Lambda|\), which is integrable
by Theorem~\ref{th:main}. The simultaneous bound in
Section~\ref{sec:count} gives
\[
  (\log 2)\kappa_n^*=B_{L_n}(n)+A_{L_n}(n)
          \le \E[Y\mid\calF_n]+\tau^2 .
\]
Indeed \(A_{L_n}(n)<\tau^2\) whenever a prediction is made, and
the trivial subgroup has zero quotient entropy. The right side
is uniformly integrable. This proves \(L^1(\Prob)\) convergence.

\emph{The two measures.}
For every measurable \(D\subseteq\Omega\), Fatou's lemma and the
single attaining rule give
\begin{equation}\label{eq:variational}
 \inf_{\text{admissible rules}}\liminf_n
          \E[\ind_D\kappa_n]=\E[\ind_D\mathcal C].
\end{equation}
Substitution in \eqref{eq:main} proves the operational identity.
More explicitly, on any cylinder \(D\), for all \(n\) beyond
its defining prefix we have \(\E[\ind_D I_n]=Q(D)\). Hence
\[
 \lim_n\E\big[\ind_D(I_n-(\log 2)\kappa_n^*)\big]
                              = b\int_D r\,d\mu .
\]
The negative part of the difference has expectation tending to
zero. It converges almost surely to zero and is bounded by the
uniformly integrable sequence \((\log 2)\kappa_n^*\).
Thus the same formula holds for the positive part. Since cylinders
generate the branch sigma field, these limits determine the entire
singular measure. The cylinder restriction here is essential.
On \(E=\bigcup_k E_k\), all the fair expectations with indicator
\(\ind_E\) vanish, whereas \(b\int_E r\,d\mu\) can be positive.
This is compatible with \eqref{eq:variational}, which concerns
the absolutely continuous part.
\end{proof}

For the source on \(\Z/2\times\T\) in
Example~\ref{ex:mixed}, the optimal limiting cost is one bit.
The initial deficit is two bits. The other bit is the total mass
of the singular component in bits, supported on the active set
of the circle coordinate.

\begin{remark}[Tests on the compact group]
The optimum is unchanged if the test may read symbols in \(G\)
itself. At each depth allow a finite list of templates, with a
presentation \eqref{eq:borderletters} for every symbol, Borel
multiplicities and error bounds, and Borel rank as a function
of the array. Use Haar measure in the definitions of the dimension
law, mean error and response. For each row draw the first \(s_n\)
entries independently from Haar measure and determine the last by
the sum.

Indeed, the proof of Theorem~\ref{th:degrank} for \(R_K\) works
directly with \(G\) compact and \(K\) open. The labels still belong
to the finite group \(G/K\). Use Haar masks and padding in \(G\)
and a Haar shift in \(K\) for each copy. Translation invariance gives
the stated row law, and the rank and entropy averages are measurable
by the hypotheses. Once the masks, padding and shifts have been
fixed, the finitely many messages and guesses use only finitely
many symbols. The remainder of the proof takes place in exactly
the same finite product of matrix spaces. No measurable choice of
approximating bases is needed. The preceding lower bound therefore
applies with \(G,K\) themselves in place of \(H_n,K_n\), and the
scalar construction is still available.
\end{remark}

\subsection{What can be decoded from the type}

Return to the finite symbol group of Theorem~\ref{th:degrank}. Suppose \(R(z)\le\rho_0<1\) off \(K\). First omit the closure. For any array the test and its unperturbed
version agree on the tensor product of the common kernels and the
auxiliary space. Thus their normalized ranks differ by at most
\(\sum_c\eta_{z_c}\), where \(c\) runs through the cells of the array.
This estimate is independent of the number of summands in the test.
Each entry on a uniform row of prescribed
sum has uniform marginal, so the two mean ranks differ by at most
\(\Delta=h(s+1)\bar\eta\). Consequently Theorem~\ref{th:price} applies
to the unperturbed types with
\[
 e=1-(R(0)-\Delta)_+^\ell
          +(N-1)\min(1,\rho_0+\Delta)^\ell
\]
whenever this expression is at most \(1/2\).

A rank can decrease under specialization, so that an upper bound on
an incorrect rank need not hold for the approximating tuples.
At the invertible endpoint there is a direct remedy.

\begin{prop}[The invertible endpoint]\label{prop:specendpoint}
Suppose \(\eta_z=0\) for all \(z\), but allow the orbit closures
in \eqref{eq:borderletters}. If \(R(0)=1\) and \(R(z)=0\) off \(K\),
the pre-specialization type \(T\) determines \(Z+K\) and the minimum
presentation entropy remains \(\log_2 N\).

More generally, let \(R_{\rm st}(z)\) denote the mean normalized
rank of a sufficiently high power of the test on the slice of sum \(z\).
If \(R(z)\le\rho_0\) off \(K\), the conclusion of
Theorem~\ref{th:price} holds for the original types with
\[
 e=1-R_{\rm st}(0)^\ell+(N-1)\rho_0^\ell
\]
whenever \(e\le1/2\). In particular \(R_{\rm st}(0)=1\) if \(R(0)=1\).
\end{prop}
\begin{proof}
For a matrix \(D\) of order \(a\), put \(r(D)=\operatorname{rank}(D^a)/a\).
This is the fraction of nonzero eigenvalues counted with algebraic
multiplicity. It is at most \(\rho(D)\), multiplies under tensor
products and averages by dimension under direct sums.

Fix an array. Conjugating the tuple at each symbol conjugates the
test by the tensor product of the cell basis changes and the identity
on the auxiliary space. The coefficients of its characteristic
polynomial are polynomial in the tuples and constant on the product
of their orbits. They are therefore constant on the product of the
orbit closures. In particular \(r(D)\) can be computed before
specialization. The proof of Theorem~\ref{th:price} now applies
verbatim with \(r\) as the score, since \(R_{\rm st}(z)\le R(z)\).

At the exact endpoint, the original test is invertible on every
zero-sum array and nilpotent on every array of signed sums with \(z\) outside
\(K\). A shared supported type in two distinct cosets would give
the same direct summand in both arrays in the proof of
Theorem~\ref{th:exactprice}. That summand cannot be both invertible
and nilpotent. The scalar construction still attains equality.
\end{proof}

The distinction between \(R(0)\) and \(R_{\rm st}(0)\) is essential.
The conclusion for ordinary normalized ranks in Theorem~\ref{th:price}
can fail under degeneration alone.

\begin{example}[A single type before specialization]\label{ex:oneblock}
Let \(G=\Z/2\), \(K=0\), \(h=s=1\), and let \(J\) be a nilpotent
Jordan block of order \(d\). Use one type of dimension \(d^2\) with
two letters \(J\otimes I\) and \(I\otimes J\). For symbol zero
specialize the second letter to zero, and for symbol one specialize
the first to zero. These are simultaneous orbit degenerations, since
a diagonal change of basis on one factor takes \(J\) to \(tJ\) for
\(t\ne0\) while fixing the letter on the other factor.
Denote the specialized letters by \(U(z),V(z)\). The test
\[
           U(z_1)\otimes U(z_2)+V(z_1)\otimes V(z_2)
\]
has \(R(0)=(1-1/d)^2\) and \(R(1)=0\), although the type before
specialization is constant. In particular \(\calI_2(Z;T)=0\), whereas taking \(\ell=1\) and
using \(R(0)\) in Theorem~\ref{th:price} would give a lower bound
tending to \(1/2\) bit. All the correct matrices are nilpotent.
\end{example}

A small rank perturbation can itself change \(r(D)\) from zero to one,
as is seen by completing a nilpotent Jordan block to a cyclic permutation
matrix. In Appendix~\ref{app:flags} we show that a filtration with
completely reducible quotients gives a decoding bound when the
algebras generated by the templates are sufficiently small.

\paragraph{Entropy and mutual information.}
For scalar templates \(\kappa_{\rm cell}=H_2(T)\). The following
example separates this entropy from \(\calI_2(Z;T)\) even when the
test is invertible on every zero-sum row.

\begin{example}[Scalar templates]\label{ex:scalar}
Let \(G=\Z/N\), \(K=0\), \(N\ge2\), and \(0<\eta<1\). There is a
one-row test with \(s+1\) columns, \(O(s\log N)\) letters and auxiliary
dimension \(O(\log N)\), over any algebraically closed field, such that
the normalized rank is one on every zero-sum row and at most \(7/8\)
on every other row. It admits a presentation \eqref{eq:borderletters}
with \(\eta_z\le\eta\), at most \(\lceil N/\eta\rceil\) scalar types
and \(\calI_2(Z;T)=0\).
\end{example}

\begin{proof}
We first realize any finite list of scalar functions \(f_i:G\to k\)
as letters \(f_i(z)I\). Take \(d=\lceil N/\eta\rceil\) and a diagonal
matrix \(A\) with \(d\) distinct entries. Choose distinct \(\lambda_z\)
in the field and polynomials \(P_i\) of degree less than \(N\) with
\(P_i(\lambda_z)=f_i(z)\). The common tuple \((P_i(A))_i\) is a
sum of \(d\) scalar tuples, the same for every \(z\).

For each \(z\) there is a matrix \(A_z\) differing from \(A\) by
rank at most one with characteristic polynomial \((X-\lambda_z)^d\).
Indeed, in a cyclic basis for \(A\) change only the last column of
its companion matrix. The subspace
\[
           \bigcap_{j=0}^{N-2}\ker\big((A_z-A)A^j\big)
\]
has codimension at most \(N-1\). Its vectors satisfy \(A_z^i v=A^i v\)
for \(0\le i<N\), by induction. Thus all the perturbations
\(P_i(A_z)-P_i(A)\) vanish on this subspace.
Conjugating in a Jordan basis and scaling the nilpotent part to zero
specializes all \(P_i(A_z)\) simultaneously to \(f_i(z)I\).
The type law before the perturbation is independent of \(z\).
In particular, taking the \(N\) point indicators gives an exact
test by summing the products for zero-sum strings.

To reduce the number of letters, write \(\|x\|_{\T}\) for distance
to zero on \(\R/\Z\). There are \(m=O(\log N)\) characters
\(\chi_j:G\to\R/\Z\) such that, for every \(z\ne0\),
\[
             \#\{j:\|\chi_j(z)\|_{\T}\ge1/4\}\ge m/8 .
\]
Indeed, for a uniform character the value at \(z\) is uniform on
a cyclic group of order \(a\ge2\). At least \(a/4\) of the integers
in \([0,a)\) lie in \([a/4,3a/4]\), by direct counting.
Independent sampling, Hoeffding's inequality and a union bound give
the assertion.

Round each character value to the nearest multiple of \(1/B\)
modulo one, with \(B=16(s+1)\), breaking ties by a fixed rule.
Use the \(mB\) indicators of these rounded values as scalar functions.
In auxiliary coordinate \(j\) accept if the sum of the \(j\)-th
rounded values has distance at most \(1/16\) from zero. This is a
permitted test. For each accepted string of rounded values take the
product of the corresponding indicators with the projection onto
coordinate \(j\), and sum over strings and coordinates. The rounding
error in a row is at most \(1/32\). Thus every coordinate accepts
a zero-sum row and at least \(m/8\) reject any other row. The rank
fraction is exactly the fraction accepting, in every characteristic.
\end{proof}

In this construction one may choose the diagonal entries of \(A\)
so that all \(d\) scalar tuples are distinct. Indeed, at least one
indicator is nonconstant, and its interpolating polynomial has finite
fibres over the infinite field \(k\). The type is then uniform on
\(d\) values for every symbol. In particular, for \(N=\lambda^t\)
with \(\lambda\) a fixed prime, \(s\asymp t^2\) and \(\eta=t^{-10}\),
\[
 \calI_2(Z;T)=0,\qquad
 \kappa_{\rm cell}=H_2(T)=\log_2 N+O(\log t).
\]
\section{An application to the Tate conjecture for divisors}\label{sec:tateapplication}

The rank tests constructed in \cite{Tate} satisfy pointwise estimates
on the two classes of arrays. In this setting the entropy inequality
gives a lower bound for the number and dimensions of the templates.
Only the quotient need be finite.

\begin{cor}\label{cor:tateuniform}
Fix \(B_0>0\). Suppose an abelian group has a quotient of order
\(N\ge2\), \(\dim M\le N^{B_0}\), \(s\) is a prime power and
\(\ell=\lfloor(s+1)/h\rfloor\ge1\). Suppose the normalized rank is
at least \(1-f\) on every array of zero row sums and at most
\(1-\delta\) on every array of signed sums \(\epsilon_i z\) with
nonzero image of \(z\) in the quotient. In \eqref{eq:borderletters}
let the list length be \(L\), the maximum type dimension \(D_0\),
and \(\eta_z\le\eta\) uniformly. There are constants \(c>0,m_0\)
depending only on \(B_0\) such that, if \(s^2\log_2 N\ge m_0\) and
\[
          s^4\eta+s^2\ell f+s^2N(1-\delta)^\ell\le c ,
\]
then
\[
                    \log_2 L+2\log_2 D_0\ge \tfrac14\log_2 N .
\]
\end{cor}
\begin{proof}
Otherwise take a sequence of counterexamples with \(c\downarrow0\)
and \(m_0\to\infty\). Use the affine plane construction with zero
masks throughout the proof of Theorem~\ref{th:degrank}, using the version for \(R\).
Only finitely many symbols occur. The pointwise hypotheses bound
\(w\le s^2(N-1)(1-\delta)^\ell\), \(f_{\rm product}\le s^2\ell f\)
and \(d\le s^3h\ell\eta\le2s^4\eta\), where \(f_{\rm product}\)
denotes the quantity called \(f\) in that proof. The common block
cost is at most \(C(\log_2 L+2\log_2 D_0)\) and
\(C=b_0s^2+sh\ell\le 3s^2+s\le(7/2)s^2\), since \(s\ge2\).
Theorem~\ref{prop:degadd} gives a lower bound of
\((2/7-o(1))\log_2 N\) for the expression on the left,
a contradiction.
\end{proof}

Taking \(c<1/12\) as well excludes \(\max(L,D_0)\le N^c\),
which gives \cite[Corollary~2.14]{Tate}. If the errors are bounded separately
for each letter, the sum of their rank fractions bounds the
codimension fraction of the common kernel. This gives the estimate
used in \cite[Corollary~7.2]{Tate}.

\paragraph{The asymptotic estimate.}
Now take a finite symbol group with \(R(z)\le1-\delta\) off \(K\).
Suppose \(h\) and \(\delta>0\) are fixed, \(\log N\asymp t\) and \(\log\dim M=O(t)\). It suffices that
\[
          t=o(s),\qquad 1-R(0)=o(t^{-3}),\qquad
          \bar\eta=o(t^{-4})
\]
to obtain \(\kappa_{\rm cell}\ge(1-o(1))\log_2 N\).
Indeed, with \(\ell=\lceil Ct\rceil\) for a sufficiently large
constant \(C\), the three error terms in the version of \eqref{eq:degerror} for \(R\), with \(D_M=O(1)\), are bounded
by constant multiples of \(t^3(1-R(0))\), \(t^2N(1-\delta)^\ell\)
and \(t^4\bar\eta\), respectively. In particular
\(L,D_0=\exp(o(t))\) is impossible, giving \cite[Theorem~2.7]{Tate}.

\paragraph{The surface construction.}
Suppose that the cycle map in
\cite[Theorem~1.1]{Tate} is not surjective. We use only the geometric
constructions of \cite[Theorems~3.11 and~5.1]{Tate} at this step.
Write \(\lambda\) for the prime denoted by \(\ell\) there and \(q\)
for the fixed field size in the construction. At level \(t\) the
symbol group is \(\Z/\lambda^t\) and the kernel of the map
\(a\mapsto a\beta_t\) has bounded order. Hence \(\log_2 N=
t\log_2\lambda+O(1)\). There are \(h=q+1\) rows, one positive and
\(q\) negative. Take the thickness \(t^{14}\), a power of two
\(s\in[t^2,2t^2)\), and the least power \(R_*\) of \(q\) with
\(R_*\ge t^{13}\), as in \cite[Section~12.4]{Tate}. The thickness
condition \(qAR_*\le t^{14}\) holds for the fixed geometric constant
\(A\) and all large \(t\). The resulting bounds are
\[
 \begin{gathered}
 \log_2\dim M=O(t),\qquad L,D_0=t^{O(1)},\qquad \eta=O(t^{-12}),\\
 1-R(0)=O(s/R_*)=O(t^{-11}),\qquad \rho_0=1-\delta
 \end{gathered}
\]
for a fixed \(\delta>0\). Choose \(\ell=\lceil Ct\rceil\)
with \(C\) fixed and \(C(-\log_2\rho_0)>\log_2\lambda\), decreasing
\(\delta\) if necessary. Then \(r=h\ell=O(t)=o(s)\).
The contributions of \(r^2\ell(1-R(0))\) and \(r^4\eta\)
are both \(O(t^{-8})\), and \(r^2(N-1)\rho_0^\ell\) is
exponentially small. Theorem~\ref{th:degrank} yields
\[
       (1-o(1))\log_2 N
          \le\kappa_{\rm cell}\le\log_2 L+2\log_2 D_0=O(\log t).
\]
Since \(\log_2 N=t\log_2\lambda+O(1)\), this is impossible for
large \(t\). Hence the cycle map is surjective, as in
\cite[Section~12.4]{Tate}.
\clearpage
\appendix
\section{Supporting lines for the binary comparison}\label{app:tangents}

We verify the estimate used in Lemma~\ref{lem:binary}. Write
\(\ell(u)=\log((1-u)/u)\). A tangent to \(B(a,b')\) in the first argument at any \(a_*\le h(.02)\) has value at most \(a\) for \(a\ge h(w)\), provided \(b'\le h(v_0)\), for either pair
\[
                   (v_0,w)=(.18,.36),\qquad (.02,.18).
\]
Indeed the slope is at most one. At \(a=h(w)\) the highest such tangent is based at \(h(u)\) with \(u=.02\). Write \(z=u+(1-2u)v\) and \(B_0=(h(w)-h(u))/\ell(u)\). Its value as a function of \(v\) is
\[
 T(v)=h(z)+B_0(1-2v)\ell(z).
\]
The sign of \(T'(v)\) is the sign of
\[
 1-2u-2B_0-B_0\frac{1-2z}{z(1-z)\ell(z)} .
\]
This is increasing since the fraction equals \(2\sinh(\ell(z))/\ell(z)\). The maximum is at an endpoint. At zero the value is \(h(w)\). At the other endpoint it is less than \(.622\) and \(.461\), respectively, while \(h(w)>.653\) and \(>.471\). These strict bounds follow, for example, by reducing logarithms to \([1,2]\) by powers of two and using ten terms of the series for \(2\operatorname{arctanh}((x-1)/(x+1))\), bounding the remainder geometrically.

\section{Bounds for the leading characters}\label{app:spectral}

Assume \(G\) connected and \(x>0\). We use the notation of
Theorem~\ref{th:ray}.

\paragraph{Extremizers at fixed relative entropy.}
Define \(Z(t)=\int_0^1 e^{t\cos(2\pi u)}\,du\) and \(a(t)=(\log Z)'(t)\). For \(x>0\), let \(t_x>0\) solve \(t_xa(t_x)-\log Z(t_x)=x\). Indeed, the derivative of the left-hand side is \(t\) times the variance of the cosine under the tilted law and is strictly positive. As \(t\to\infty\) the tilted laws converge weakly to a point mass, so their relative entropies tend to infinity by lower semicontinuity. We claim that
\begin{equation}\label{eq:bestmode}
             \rho\le a(t_x)^2.
\end{equation}
Equality holds precisely when almost every conditional law is a tilt
\(e^{t_x\operatorname{Re}(z_w\chi)}/Z(t_x)\) along one common nontrivial character, with a tag-dependent phase \(|z_w|=1\).

Indeed the entropy cost of a coefficient of modulus \(u\) is at least
\(F(u)=tu-\log Z(t)\), where \(a(t)=u\), by nonnegativity of KL to the phase-aligned tilt. The function \(v\mapsto F(\sqrt v)\) is strictly convex. Its derivative at \(a(t)^2\) is \(t/(2a(t))\), strictly increasing because
\[
 \frac{a(t)}{t}=\frac12
   \frac{\sum_{j\ge0}(t^2/4)^j/((j!)^2(j+1))}
        {\sum_{j\ge0}(t^2/4)^j/(j!)^2}
\]
strictly decreases, by the decreasing ratios of coefficients. Jensen on the squared coefficient proves \eqref{eq:bestmode}. Equality requires both constant modulus and equality in the KL comparison on almost every fibre.

\paragraph{A bound for dissociated sets.}
A finite family \(\Delta\) is dissociated if no nontrivial product with exponents in \(\{-1,0,1\}\) is the identity. For comparison with the entropy method for Chang's theorem on finite abelian groups, see Lee \cite[Section~3]{Lee}. In the present setting every such family satisfies
\[
       \sum_{\chi\in\Delta}\big[\log2-h((1+\sqrt{s_\chi})/2)\big]\le x .
\]
Indeed on each fibre rotate the characters so their real parts \(Y_\chi\) have means \(u_\chi=|\widehat f_w(\chi)|\). The Haar integral of \(\prod_\chi(1+u_\chi Y_\chi)\) is one by dissociation. Comparing the density with this product by KL and bounding each logarithm below by its chord between \(Y_\chi=\pm1\) gives the fibrewise inequality with \(u_\chi\) in place of \(\sqrt{s_\chi}\). The bracket has a nonnegative power series in the squared modulus, so Jensen gives the claim. In particular a maximal dissociated subset of \(L_0\) has size at most \(2x/\rho\) and spans \(L_0\) using exponents \(0,\pm1\). This bounds the number of leading characters without a dimension assumption.

\section{Decoding through an invariant filtration}\label{app:flags}

Theorem~\ref{th:degrank} bounds the entropy of the presentation.
Under additional hypotheses on the algebra generated by the letters,
the original type itself carries information about the symbol, even
after both operations in \eqref{eq:borderletters}. We use the notation
of Sections~\ref{sec:exchange} and~\ref{sec:degenerate}. Put \(r=h\ell\).

Choose on each template an increasing invariant filtration of length
at most \(D\) with completely reducible successive quotients.
Here invariance refers to all the letters, and completely reducible
means a direct sum of simple modules for the algebra they generate.
A composition series gives such a filtration with
\(D=\max_a d_a\). For each \(z\) let \(S_z\) be the dimension of
the unital algebra generated by the unperturbed tuple at \(z\). Thus
\[
        S_z\le\sum_{a:u_a(z)>0}d_a^2 .
\]
Put \(p=hs\), an upper bound for the number of stored cells read
in one comparison before repetition, and \(\beta=\E\min(1,S_Z\eta_Z)\).

\begin{theorem}[Decoding on invariant layers]
Suppose \(R(0)\ge1-f\) and \(R(z)\le1-\delta\) off \(K\).
For \(a_0>0\) put
\[
 g=\delta-2p\beta-\big(1+2a_0(D-1)\sqrt p\big)f-2e^{-2a_0^2}.
\]
If \(g>0\) and \(e_*=N\exp(-\ell g^2/2)\le1/2\), then the type
\(T\) before perturbation and specialization satisfies
\[
 \Gamma(s,h\ell)\calI_2(Z;T)
       \ge\log_2 N-h_2(e_*)-e_*\log_2(N-1).
\]
For the construction with vertical fibres, the same statement holds
with \(\Gamma(s,h\ell)\) replaced by \(1+2/L\) and \(p\) by
\(hrL^2\), where \(r=h\ell\) and \(rL^2\le s\).
There is no bound on the memory or auxiliary dimension.
\end{theorem}

\begin{proof}
\emph{The surviving subspace.}
Fix \(z\), and first work before specialization in the basis giving
the direct sum. Let \(V\) be this module, \(\mathcal A_z\) its image
algebra, and \(H\) the common kernel of the errors. Then
\[
 V'=\{v\in V:\mathcal A_z v\subset H\}
 \quad\text{satisfies}\quad
 \operatorname{codim}_V V'\le S_z\eta_z\dim V .
\]
Indeed, it suffices to impose the conditions for a basis of
\(\mathcal A_z\). Since the algebra is unital, \(V'\subset H\).
It is invariant under the perturbed letters and they act there by
the original maps. Take the direct sum of the chosen filtrations,
padding by repeated steps to length \(D\), and intersect with \(V'\).
Each new layer embeds in the corresponding original layer and hence
is a direct sum of a submultiset of its simple constituents.

This last description persists under specialization. There are finitely
many choices of the submultisets. For each choice consider invariant
flags in the memory, ending at a possibly proper subspace, with the
prescribed layer dimensions. Requiring a layer \(U\) to be the
prescribed sum \(\bigoplus_i L_i^{m_i}\) of pairwise nonisomorphic
simples is closed. Indeed, impose
\(\dim\operatorname{Hom}(L_i,U)\ge m_i\) for each \(i\), where
the maps must intertwine the letters. These are closed rank conditions
on linear systems in local coordinates on the flag variety.
By Schur's lemma over the algebraically closed field, the sum of
the simple submodules of \(U\) then has dimension at least
\(\sum_i m_i\dim L_i=\dim U\), proving the assertion.
Invariance is closed as well. Projection from the product with the
projective flag variety is closed. Taking the finite union proves
that the specialized letters admit such a flag, losing at most a
fraction \(\min(1,S_z\eta_z)\) of the memory.

\emph{A score determined by the original type.}
At each stored cell sample the original type by dimension, then
sample a simple constituent of its chosen layers by dimension,
counting multiplicity. Conditional on the type this second sampling
is independent of the symbol. In the comparison replace the stored
letters by these simple tuples. Leave the padding, the last entry
of each row and the auxiliary space unchanged. The score is the
resulting normalized rank.

Fix an array and denote its original normalized rank by \(a\).
For the analysis only, mark the simple copies in the full layers
which survive in the preceding construction. We can do this after
choosing any matching of isomorphic copies. The probability of
sampling an unmarked copy somewhere is at most
\[
                 b=\sum_{c\ {\rm stored}}\min(1,S_{z_c}\eta_{z_c}).
\]
Write \(n_0\) for the full side length of the test. On the tensor
product of the surviving spaces, including the unchanged factors,
filter by the sum of the layer indices. More precisely, step \(j\)
is the sum of the tensor products of steps with index sum at most
\(j\). Splitting the filtrations as vector spaces shows that its
\(j\)-th quotient is the direct sum of the products of layers of
total index \(j\). The induced test there is the direct sum of the
corresponding simple tests with multiplicities.

The sum of their ranks over all layers is at most \(n_0 a\), by
block triangularity. On each individual layer the nullity is at most
\(n_0(1-a)\). Indeed, for consecutive invariant spaces \(U_-\subset U_+\)
and the full test \(A\), the kernel on the quotient is
\((U_+\cap A^{-1}U_-)/U_-\), of dimension at most \(\dim\ker A\).
Both estimates are in the original dimension. Thus the mean score
is at most \(a+b\).

Let \(Y\) be the total index in the independent sampling from the
full layers. Its summands have ranges of length at most \(D-1\).
By Hoeffding's inequality,
\[
 \Pr\big(|Y-\E Y|> a_0(D-1)\sqrt p\big)\le 2e^{-2a_0^2},
\]
with zero tail for \(D=1\). There are at most
\(1+2a_0(D-1)\sqrt p\) integers in the indicated central interval.
The expected deficiency of the score on marked choices in each such
layer is its nullity divided by \(n_0\). Counting the tail and all
unmarked choices at full deficiency, the mean score is at least
\[
         1-b-2e^{-2a_0^2}-(1+2a_0(D-1)\sqrt p)(1-a).
\]

\emph{Decoding.}
Use the disjoint sets and masks of Theorem~\ref{th:price}.
For each guess take the arithmetic mean of the scores from the
\(\ell\) groups of \(h\) rows. Conditional on the message, these
groups are independent, and each stored symbol read has uniform
marginal. Thus the lower bound on the correct mean exceeds the
upper bound on any incorrect mean by at least \(g\), since
\(\E b\le p\beta\).
Threshold halfway between these bounds. Hoeffding's inequality for
scores in \([0,1]\) and a union bound over the \(N\) guesses give
error at most \(e_*\). The decoder need not know the markings.
The extra sampling uses only the types and independent randomness.
Fano's inequality and conditional subadditivity as in
Theorem~\ref{th:price} give the result. The variant follows since
each of the \(h\) rows uses at most \(rL^2\) stored cells.
\end{proof}

For the parameters of \cite[Theorem~2.7]{Tate}, assume in addition
that \(\max_z S_z=o(t^9)\). We may take \(D\le\max_z S_z\).
Indeed, discard unused types and let \(A\) be the image algebra of
one remaining template. Projection gives \(\dim A\le S_z\) for any
symbol using that template. The template is a quotient of a finite
direct sum of copies of the left regular module of \(A\). Taking a
composition series on all copies in parallel and passing to the
quotient gives completely reducible layers in at most \(\dim A\) steps.

Here \(h\) and \(\delta>0\) are fixed, \(s\asymp t^2\),
\(\log N\asymp t\) and \(f,\eta_z\le t^{-10}\).
Choose \(a_0\) large and fixed, then \(\ell=\lceil Ct\rceil\)
with \(C\) sufficiently large. Since \(\beta=o(t^{-1})\) and
\(D=o(t^9)\), we can take \(L\to\infty\) so slowly that
\(rL^2\le s\) and, for \(p=hrL^2=O(tL^2)\),
\(p\beta+D\sqrt p\,f=o(1)\). Then \(g\ge\delta/2\) for large \(t\)
and \(e_*=o(1)\). The theorem gives
\[
             H_2(T)\ge\calI_2(Z;T)\ge(1-o(1))\log_2 N .
\]

\section{Products of block operators and exchange}\label{app:exchange}

The estimate for block operators in Lemma~\ref{lem:pricedblock} gives a quantitative version of
\cite[Lemma~2.12 and Corollary~2.22]{Tate}. For exchange of the
two \(k[F]\) factors of Theorem~\ref{prop:degadd}, assume \(m\to\infty\) and \(\log_2 a=O(m)\). In the approximants allow a fixed number \(k_0\)
of block operators of costs bounded by \(c_i\), with arbitrary local
maps between them, independent decompositions, and an overall error
of relative rank \(o(1)\) before closure. Then
\[
          \liminf\frac{(\sum_{i=1}^{k_0}\sqrt{c_i})^2}{m}\ge1 .
\]
For this assertion use \(p=0,v=1\). The value of exchange is
\(C_1+2m(\sqrt{1+u^2}-1)\) by the wire formula. For pointwise bounds
\(\tau_i\), give the factors consecutive intervals of positive
lengths \(v_i\) summing to one. The total excess of their product
is at most \(\sum_i v_i\alpha_{1/2}(u/v_i)\tau_i\) by dilation and
local contraction. Use \eqref{eq:priceerror} with \(x=1/3,y=2/3\).
Taking \(u=m^{-1/2}\) and applying the tensor power
truncation of Theorem~\ref{prop:degadd} to each factor separately, every
subsequential limit \(b_i\) of the ratios \(c_i/m\) along a common
subsequence satisfies \(1\le\sum_i b_i/v_i\). We may cap each \(c_i\)
at \(2\log_2 a\) to ensure boundedness. Taking the infimum over
the \(v_i\) gives the assertion, including zero \(b_i\) by continuity.
For at most \(L\) types of dimension at most \(D_0\), each cost is
at most \(\log_2 L+2\log_2 D_0\). Hence for fixed \(k_0\),
\[
       \log_2 L+2\log_2 D_0\ge (k_0^{-2}-o(1))m .
\]
For every \(0<c<k_0^{-2}\) it follows that
\(\log_2 L+2\log_2 D_0\ge cm\) for all sufficiently large \(m\)
and sufficiently small relative error, with a fixed upper bound on
\((\log_2 a)/m\). Otherwise a sequence with \(m\to\infty\) and
relative error tending to zero would violate the displayed inequality.
\clearpage
\begingroup
\small
\raggedright

\endgroup
\end{document}